\documentclass[10pt]{amsart}
\usepackage{amssymb,url}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\PP}{\mathsf{P}}
\newcommand{\SAT}{\mathsf{3SAT}}
\DeclareMathOperator{\rev}{rev}
\newcommand{\slot}[1]{\mathsf{#1}}
\newcommand{\bits}[1]{\mathtt{#1}}
\newcommand{\ord}{\prec}
\begin{document}
\title[Flat foldability of three-row maps]{Flat foldability of three-row maps is NP-complete}
\author{Nazeeh Abdul-Hadi\\ Independent Researcher, Blacksburg, VA, USA\\ \texttt{nazeeh.hadiabdul@gmail.com}\quad ORCID: 0009-0002-8713-2577}
\date{December 14, 2026 (revised December 20, 2026)}
\begin{abstract}
We prove that deciding flat foldability of a $3\times n$ square grid
with a prescribed mountain or valley on every internal unit segment
is NP-complete. The question concerns existence of a static flat state.
The reduction from three-literal satisfiability uses quadratically many
columns. First we encode a formula by a strip of stamps with additional
comparisons between layers. We then implement the comparisons by
ordinary creases. A seven-column block forces a common permutation
on multiple passes of the map. Blocks of two different widths test the relative order of
selected copies while allowing others to lie on either side.
We supply refutations for the fixed finite order calculations.
In fact every language in NP reduces by a projection keeping both
transverse seams fixed at each input length. Each bit appears
three times as itself and three times negated. Distinct locally
admissible maps with the same seams and mountain counts per row
differ in at least six labels.
Hardness also persists when given an order respecting every label
in which the only two crossings involve the bottom corners.
Deciding whether the map has no fold but every proper subrectangle
folds is DP-complete. We give exponential lower bounds on the
size of decomposable circuits describing attainable comparisons.
Unrestricted recognition is NP-complete at every fixed height at
least three.
\end{abstract}
\maketitle

\section{Introduction}

In the map folding problem of Edmonds one is given a rectangular
grid of unit squares. Each common edge of two squares is marked
mountain or valley, and every marked edge must fold through
$180^\circ$. Can the cells be stacked on a single square without
self-crossing, respecting the marks? Morgan records the question
and the conjecture of NP-completeness from 1997. His thesis
presents the $O(n^9)$ algorithm of Demaine and Morgan for two
rows \cite[Chap.~4]{Morgan}. In October 2026
Eppstein \cite[slide~10]{Eppstein} singled out three rows as an
open case.

\begin{theorem}\label{main}
Deciding unrestricted static flat foldability of a fully labelled
$3\times n$ map is $\NP$-complete. A formula with $t$ variables and
$\ell$ clauses of three literals reduces to a map of width
$O((t+\ell)^2)$. The output consists of the dimensions and the
$5n-3$ mountain--valley labels.
\end{theorem}

In particular, a polynomial-time algorithm in the explicit input
model exists if and only if $\PP=\NP$. The reduction is deterministic
and many-one. The input carries no layer comparisons or instructions for folding.

\subsection{The order model}
We use the static model of \cite[Secs.~1.1.1, 1.1.3]{Morgan}.
Number rows and columns from zero. Fix the orientation of the
upper left cell. Direct each hinge from the cell required lower
to the cell required higher in the stack. The cell of even
checkerboard parity $r+c$ is lower for a mountain, higher for
a valley. Thus we may prescribe arrows directly. The labels are
recovered from the arrows using the \emph{physical} cell indices.

A \emph{page} is one of the four sides of the folded square.
The hinge between columns $c,c+1$ is on $H_{c\bmod 2}$ and the
hinge between rows $r,r+1$ is on $V_{r\bmod 2}$. Each page is a
matching. A fold is a strict total order $\ord$ of the cells,
from bottom to top, respecting the arrows and satisfying the
following condition. For any two directed edges $(a,b),(c,d)$
of a page, neither
\[
 a\ord c\ord b\ord d\qquad\text{nor}\qquad c\ord a\ord d\ord b
\]
is allowed. Equivalently, their intervals are disjoint or nested.
This is precisely the test for crossing attachments along that side
of the square. The order restricts to a valid order on any subset
with any retained hinges and their original pages. Testing a
permutation of the $3n$ cells takes $O(n^2)$ comparisons, proving
membership in $\NP$.

\subsection{Prior work and proof strategy}
Simple folds restrict the motion \cite{Arkin}. Bern and Hayes
\cite{BH} studied general crease patterns. Akitaya et al.\
\cite[Sec.~3]{Box} identified errors in the crossover construction and
layer bound of \cite{BH}. Their new reductions use perpendicular
crossovers. In particular, they proved $\NP$-completeness for assigned box pleating,
which permits omitted grid edges and diagonals. Their Table~1
leaves maps and orthogonal patterns open. Theorem~\ref{main} gives
hardness for both. Upward book embedding is hard with four
matching pages \cite{ADHL} or two general pages \cite{DFR}.
Here the grid fixes the graph and all pages. Hull, Michelen and
Yap \cite{HMY} study random locally admissible assignments.
For two rows, Jia and Mitani \cite{JM} use order extensions of
a strip, and Fofonov \cite{Fofonov} classifies the orders of
maps with period-two assignments.

Eppstein \cite{Ply} gives a fixed-parameter algorithm in terms
of the ply and the treewidth of the adjacency graph of the
folded arrangement. A map has just two arrangement cells, the
inside and the outside of the square, so this graph is $K_2$.
The ply is $3n$ for three rows. Theorem~\ref{main} implies that
dependence on ply cannot be removed while retaining a polynomial
bound at fixed treewidth for labelled patterns, unless $\PP=\NP$.

Our starting point was the difficulty of passing a layer order
between the two seams $V_0,V_1$. Earlier work in this project
includes examples where matching the middle-row order of two strips
does not suffice, constructions that copy comparison bits by reflection,
and exact algorithms based on pending hinges or crossing moments
\cite{Notes,Moments}. Exponentially many distinguishable orders in
an exact search do not by themselves establish hardness of deciding
existence. We use the labels to test a \emph{chosen} collection of
inequalities in a common permutation.

Section~\ref{sec:strip} establishes hardness for a strip with
extra inequalities. Sections~\ref{sec:layout}--\ref{sec:lift}
eliminate them. We replace each stamp by a long three-row submap
called a pass. Alternate passes are reflected. At designated positions
we force corresponding cells of the passes into consecutive groups
in the order restricted to those blocks. At an even aligned column
of such a block the three row groups carry a permutation,
its reverse, and the original permutation again. The two seam
matchings enforce this relation between successive rows.
Changing block lengths at selected positions tests the permutation
while preserving this transmission. Section~\ref{sec:promises}
shows that even extensive, mutually consistent local information
is compatible with hardness. Section~\ref{sec:fixed} shows how to
encode a choice of clauses and then individual input bits
while leaving both seams fixed.
Section~\ref{sec:ends} reduces the disagreements to two corners
and classifies minimal obstructions. Section~\ref{sec:circuit} studies the
size of Boolean descriptions of the possible comparisons.
Section~\ref{sec:finite} gives the finite verification.

\section{A strip with comparisons}\label{sec:strip}

A strip has $p\ge1$ stamps $0,\ldots,p-1$ along a path. Each edge
$\{i,i+1\}$ has a prescribed direction and belongs to page
$i\bmod 2$. A \emph{test} $(U,W)$ consists of disjoint
subsets of stamps. It asks that $u\ord w$ for all $u\in U$ and
$w\in W$. The tests impose only inequalities. They do not add
intervals to either page. We ask for a noncrossing order respecting
all path directions and tests. One can equivalently list the
individual inequalities. A test with an empty side is vacuous.
Jia and Zhao \cite{JZ} consider a specified
order on a subset with no prescribed crease directions.
Umesato et al.\ \cite{USUIO} study optimizing crease width for
a prescribed strip.

\subsection{A local disjunction}
For $k=2,3$ take $m=4k+2$ consecutive stamps, numbered locally
from zero. Write $+$ for a path edge directed from $j$ to $j+1$
and $-$ for the opposite direction. Use the word
\[
 (+--+)^{k-1}(+-++-).
\]
Require stamp $0$ to be first among the $m$ stamps. Call
$1,5,\ldots,4k-3$ the signals and $h=4k-1$ the threshold.

\begin{lemma}\label{gate}
Some signal is above $h$. Moreover, any one signal can be above
$h$ with all others below it.
\end{lemma}

\begin{proof}
Suppose that all signals are below $h$. In the subpath through
$h$, the only possible local maxima apart from $h$ are signals.
Thus $0$ and $h$ are respectively first and last on that subpath.
Close it with the undirected matching pair $\{0,h\}$ on the locally
odd page. This pair encloses all other vertices and $h$ is odd, so we get
two noncrossing perfect matchings whose union is one alternating
cycle.

We recall an elementary property of such a cycle. Color the vertices
alternately black and white along it. For each edge count $+1$ if
its black endpoint is lower than its white endpoint and $-1$
otherwise. The sum is $2$ or $-2$. Indeed, either matching has
an edge with consecutive endpoints, by taking a shortest interval.
If the cycle has two vertices the assertion holds, counting both
edges. Otherwise let $x$ be black and $y$ white on such an edge,
and reverse the total order if necessary so $x\ord y$. In the other
matching let $u$ be the partner of $x$ and $v$ that of $y$.
Remove $x,y$ and replace their two incident edges of the other
matching by $vu$. The result is again a single cycle. An interval
crossing $vu$ would have separated $v$ from $u$ without separating
$x$ from $y$, hence would have crossed an old edge. The possibilities
in increasing order are
\[
 v,u,x,y,\qquad x,y,v,u,\qquad u,x,y,v.
\]
In the first two cases the three removed edges contribute $+1$
in total, in the third $-1$, just the contribution of $vu$.
Induction proves the property.

Color the even indices black. Along the subpath the summands are
the prescribed signs multiplied by $(-1)^j$ for edge $j$.
Each group $+--+$ contributes zero, the final $+-+$ contributes
three, and the closing edge contributes one. This contradicts the
cycle property.

For the converse use Table~\ref{tab:gates}. Each row is a
bottom-to-top list, split into a low and a high part. The four
high stamps include $h$ and exactly the indicated signal, above $h$.
Reading the positions of neighboring stamps gives the stated
directions and nested or disjoint intervals on each page.
\end{proof}

\begin{table}[ht]
\caption{Strip orders for a prescribed high signal $s$.}
\label{tab:gates}
\centering
\begin{tabular}{ccll}
\hline
$k$ & $s$ & Low part & High part\\
\hline
2 & 1 & $0,9,6,3,4,5$ & $2,7,8,1$\\
2 & 5 & $0,3,2,1,4,9$ & $6,7,8,5$\\
3 & 1 & $0,13,10,7,8,9,6,3,4,5$ & $2,11,12,1$\\
3 & 5 & $0,3,2,1,4,13,10,7,8,9$ & $6,11,12,5$\\
3 & 9 & $0,3,4,7,6,5,2,1,8,13$ & $10,11,12,9$\\
\hline
\end{tabular}
\end{table}

Say a vertex is \emph{exposed} on a page if it lies strictly
inside no interval on that page. In Table~\ref{tab:gates}, $0$
and $m-1$ are low and exposed on the locally odd page, and every
edge between parts is locally even. These facts follow by inspecting
the pairs $(1,2),(3,4),\ldots,(m-3,m-2)$ in each row.

\subsection{Encoding a formula}

\begin{proposition}\label{strip}
The strip problem with tests is $\NP$-complete. For $t$ variables
and $\ell$ three-literal clauses the construction uses
$10t+1+14\ell$ stamps and at most $3t+\ell+1$ tests.
\end{proposition}

\begin{proof}
Use the NP-complete problem $\SAT$ \cite[problem~11]{Karp}.
We can assume $t,\ell\ge 1$ and three positions per clause,
allowing repetition to pad shorter nonempty clauses.

Place $t$ copies of the $k=2$ block, a single stamp $z$, then
$\ell$ copies of the $k=3$ block. Each variable block starts
at an even index. Its signals $1,5$ stand for the positive and
negative literals, respectively. Each clause block starts at
an odd index. Reverse all its arrows and the condition on $0$,
making $0$ last. In zero-based indexing, variable $i$ starts at
$10i$, the stamp $z$ is $10t$, and clause $j$ starts at
$10t+1+14j$. Its three signals stand for the three positions
in the clause. The effect of reversal on Lemma~\ref{gate} is that
some clause signal must be \emph{below} its threshold.

Between consecutive variable blocks direct the path edge forward,
and between consecutive clause blocks direct it backward.
Direct both edges incident with $z$ away from $z$.
Use one test per block for the condition on $0$. A single
further test puts every clause threshold below every variable
threshold. For each distinct signed literal used in the formula,
put its variable signal below all clause signals for its occurrences,
using one test. Equivalently, one may reserve all $2t$ signed
tests, with an empty right side for any unused sign.

In any solution to the strip, choose in each clause a signal below
the clause threshold. The linked variable signal is below its own
threshold by the two kinds of cross-block tests. At most one of the
two signals of a variable can be below its threshold. Assign the
corresponding literal true whenever such a signal exists, and make
an arbitrary choice otherwise. Every clause is satisfied. Notice
that this argument does not require exactly one low signal in a
variable block. If both are high, no clause relies on the variable
for its chosen signal.

Conversely, start from a satisfying assignment. Use
Table~\ref{tab:gates} with the false sign high in each variable
block. In each clause block use the row for one true occurrence
and reverse the entire row, interchanging the low and high parts
and reversing each part. The chosen signal alone among its three
is now low. Preserve the order within each part. Let $V^-$ and
$C^-$ concatenate the low parts of the variable and clause blocks,
respectively, in block order. Let $V^+$ and $C^+$ concatenate
their high parts in reverse block order. Writing concatenation by juxtaposition,
we obtain the following order of the strip from bottom to top
\[
 z\, V^-\, C^-\, V^+\, C^+ .
\]
This places clause thresholds below variable thresholds. A low
clause signal represents a true literal with a low variable signal,
and a high clause signal follows every variable signal. All tests
and all path directions hold.

It remains to check both pages. On the globally even page, edges
between parts arise only in variable blocks. Those of different
blocks nest by the reversal of block order. They enclose the
entire low clause region and miss the high clause region.
On the odd page, the corresponding clause edges nest, enclose the
entire high variable region and miss the low variable region.
Within a block, the order has not changed except for the specified
reversal. Joins between variable blocks are on the odd page in
the low variable region. Their endpoints are exposed in their
blocks and $0$ comes before $m-1$, so successive joins are disjoint.
The edge from $z$ to the final variable block surrounds all such
joins and meets an exposed endpoint. Joins between clause blocks
lie on the even page in the high clause region, with the same
disjointness after reversal. The edge from $z$ to the first clause
block spans the entire order. This proves noncrossing.
Membership in $\NP$ follows by checking the proposed order.
\end{proof}

\section{From tests to crease labels}\label{sec:layout}

For a strip with $p$ stamps and $T$ tests we will construct a map
whose folds project onto exactly the feasible stamp orders.
Throughout the construction a \emph{pass} is the part of the grid
assigned to one stamp. We first describe every pass in aligned
coordinates, before reflecting alternate passes.

\subsection{Blocks}
Call the three rows $A,B,C$, also indexed $0,1,2$. A width-$w$
block is specified by two strings of digits. Longitudinal digit
$j$ gives the three arrows between columns $j,j+1$.
Bit $r$ is one if the arrow points to the right in row $r$.
Transverse digit $j$ gives the two arrows in column $j$, with bit
$r$ one for the direction from row $r$ to row $r+1$. Bit zero is
the least significant bit. Table~\ref{tab:blocks} gives the blocks for our main construction.
Juxtaposition of blocks always joins them by longitudinal digit $7$.
The last two single columns are used to describe restrictions.

\begin{table}[ht]
\caption{Arrows of the blocks in aligned coordinates.}
\label{tab:blocks}
\centering
\begin{tabular}{ccll}
\hline
Block & Width & Longitudinal & Transverse\\
\hline
$\slot G$ &7&$\bits{746317}$&$\bits{3013203}$\\
$\slot g$ &7&$\bits{713647}$&$\bits{0310230}$\\
$\slot X$ &14&$\bits{6553542336007}$&$\bits{02223322320303}$\\
$\slot Y$ &14&$\bits{6354255336007}$&$\bits{02332222320303}$\\
$\slot Z$ &16&$\bits{655354255336007}$&$\bits{0222332222320303}$\\
$\slot A$ &1&empty&$\bits{3}$\\
$\slot a$ &1&empty&$\bits{0}$\\
\hline
\end{tabular}
\end{table}

We call $\slot G$ and $\slot g$ guards. Interchanging rows $A,C$
takes one guard to the other. Their first and last columns are
$\slot A$ in $\slot G$ and $\slot a$ in $\slot g$. Write
$(U_j,W_j)$ for the tests. In pass $i$ use a test block
\[
 S_{ij}=
 \begin{cases}
 \slot X & i\in U_j,\\
 \slot Y & i\in W_j,\\
 \slot Z & \text{otherwise}.
 \end{cases}
\]
The word of pass $i$, from aligned left to aligned right, is
\begin{equation}\label{layout}
 \slot{GgG}\,
 (S_{i1}\slot{gG})\,(S_{i2}\slot{gG})\cdots
 (S_{iT}\slot{gG})\,\slot g .
\end{equation}
A position in this word is called a slot. All passes have even
width. Each $\slot G$ starts at an even column, and each
$\slot g$ and each test block starts at an odd column. Corresponding
slot offsets in two passes need only agree modulo two.

\subsection{Physical placement and joins}
Place the passes consecutively, from stamp $0$ to stamp $p-1$.
Reflect every odd-indexed pass left to right, transporting all
arrows with it. For an internal longitudinal boundary of aligned
index $c$ in a reflected pass of width $w$, the new index within
the pass is $w-2-c$. Its parity is unchanged. Every pass starts
at an even physical column. Thus the aligned longitudinal pages
$H_0,H_1$ agree with the physical pages, and the transverse pages
are unchanged.

Between passes $i$ and $i+1$ there are three more hinges, all
on $H_1$. They connect the aligned right ends for even $i$ and
the aligned left ends for odd $i$. Let $c$ be the aligned column of
this end in pass $i$. For the strip direction $i\to i+1$, direct
the join in row $r$ from pass $i$ to pass $i+1$ if $r+c$ is even
and the other way if $r+c$ is odd. For $i+1\to i$ reverse the three
directions. This specifies the entire input independently
of any feasible strip order. Its width is
\begin{equation}\label{width}
 n=p(28+30T)-2\sum_{j=1}^{T} (|U_j|+|W_j|).
\end{equation}
Indeed, a neutral test block and its two following guards use
$30$ columns, and each active test block saves two.

For example, take two stamps, the arrow $0\to1$ and one test.
With $U=\{0\}$ and $W=\{1\}$ the aligned words are
$\slot{GgGXgGg}$ and $\slot{GgGYgGg}$. The latter is reflected
in the map. Interchanging the two test blocks reverses the
comparison without changing the strip arrow. Both maps have
width $112$. The first folds and the second does not. We include
a direct check of both physical label strings in addition to the
general proof.

\section{What a fold must transmit}\label{sec:sound}

\subsection{Registration}
Number cells of a width-$w$ window locally by $rw+c$.
The order of $\slot G$ is unique, namely
\begin{equation}\label{guard}
 (0,7,14,15,16,19,12,3,2,9,10,11,18,17,8,1,4,5,6,13,20).
\end{equation}
Uniqueness is part of the finite lemma below. The order of $\slot g$
is its row reflection.

\begin{definition}
For two copies of a guard at a common slot, say the passes are
\emph{registered} there, in order $i,j$, if their restriction to
these two guards is obtained from the guard word by replacing each
cell with its two copies. In row $r$ and aligned column $c$ the
copies appear in order $i,j$ for $r+c$ even and $j,i$ for $r+c$
odd. Registration without specifying the order allows either choice.
The same convention applies to single columns, in row order
$A,B,C$ for $\slot A$ and $C,B,A$ for $\slot a$.
\end{definition}

Consecutiveness here concerns the indicated restriction only.
We use aligned parity even in a reflected pass. If a window in
that pass begins at an odd aligned column, one must add one to
the window-local column when computing the parity.

\begin{lemma}[Finite order tests]\label{finite}
All the following implications hold using only the indicated
windows. Different passes have common pages. In the list, block
positions in different passes correspond and no join across passes
is assumed except in \textup{(iii)}.
\begin{enumerate}
\item[\textup{(i)}] A single guard has the order just given.
\item[\textup{(ii)}] At a guard, two passes each registered with
a third are registered with one another.
\item[\textup{(iii)}] On two copies of $\slot{Gg}$, add the three
physical joins at either the left or the right end according to
the strip direction. The guards at the joined end are registered
in that direction.
\item[\textup{(iv)}] On two copies of $\slot{GgA}$, registration
at $\slot G$ forces the same registration at $\slot g$.
On two copies of $\slot{aGg}$, registration at $\slot g$ forces
the same registration at $\slot G$. Both rules also hold under
row reflection.
\item[\textup{(v)}] Let $D,E$ independently be $\slot X,\slot Y$
or $\slot Z$. In $\slot G D\slot{gA}$ and $\slot G E\slot{gA}$,
registration at $\slot G$ forces the same registration at
$\slot g$. In $\slot{aG}D\slot g$ and $\slot{aG}E\slot g$,
registration at $\slot g$ forces the same registration at
$\slot G$.
\item[\textup{(vi)}] For $\slot A\slot X\slot a$ and
$\slot A\slot Y\slot a$, the two terminal pairs of single columns
cannot both be registered with the $\slot Y$ pass first.
Here the leftmost column is even.
\end{enumerate}
\end{lemma}

Section~\ref{sec:finite} proves the lemma and gives the full
refutation procedure.

\subsection{A common permutation}
Call every guard slot except the very first and the very last
\emph{interior}. The first interior guard is $\slot g$ and
the last is $\slot G$, even when $T=0$.

\begin{lemma}\label{common}
In any fold there is a permutation $P$ of the passes such that
at every interior guard the restricted order is the guard word,
with each cell replaced by all its copies in $P$ or $\rev P$
according as $r+c$ is even or odd. The permutation respects all
strip directions and all tests.
\end{lemma}

\begin{proof}
Fix two consecutive passes. Start at their joined end.
Lemma~\ref{finite}(iii) registers them in the strip direction.
Move through the guard slots toward the opposite end, stopping at
the last interior guard encountered. For two consecutive guards
use (iv), taking just the first column beyond the target guard
in the direction of travel. It has the required type. For example,
when moving right through $\slot{gG}$ the next column is
$\slot a$, whether it comes from $\slot g$ or from a test block.
For a test between guards, (v) applies. The needed extra column
is present because the two guards surrounding a test are interior.
Thus every consecutive pair is registered at every interior guard.

At a fixed interior guard, part (ii) and induction on index
distance give registration for every pair. Reading any even
cell group gives a permutation. The pairwise restrictions force
the group order for every cell and put all copies of each cell
before all copies of the next cell. Start at the first interior
guard and now apply (iv) and (v) to \emph{every} pair, moving
right. This makes the permutation independent of the guard.
Part (iii) and the propagation for consecutive passes show that
it respects the prescribed path directions.

For a test $j$ and $u\in U_j$, $v\in W_j$, take the test blocks
of these passes with the last column of the preceding $\slot G$
and the first column of the following $\slot g$. These are exactly
the windows of (vi). Both pairs of single columns are registered
in the order read from $P$, so $u$ precedes $v$.
\end{proof}

\subsection{Recovering noncrossing at the ends}
Only the interior guards are known to carry $P$ for all pairs.
Consequently one cannot simply assume the physical joins occur
in groups ordered by $P$. We instead connect the relevant cells by paths of length $27$,
using thirteen steps in each of the two passes and the intervening
join. The following parity argument detects alternation of the
ends of these paths.

\begin{lemma}\label{parity}
Consider two vertex-disjoint paths of positive length in an ordered
vertex set. The edges of both paths alternate between the same two
matching pages. Neither page has a crossing. All four endpoint edges
lie on one page. If the four endpoints are all above all
internal vertices, or all below them, the endpoint pairs do
not alternate.
\end{lemma}

\begin{proof}
For edges $e,f$ of the first and second paths on the same page,
count ordered pairs $(x,y)\in e\times f$ with $x\ord y$. The count
is even, since the two intervals are disjoint or nested. Sum over
such edge pairs on both pages. Each pair of internal vertices is
tested twice, each pair involving an endpoint once. The contributions
with exactly one endpoint sum to an even number by the separation
assumption and the two endpoints per path. Thus the count between
the two endpoint pairs is even. Alternation would make it odd.
\end{proof}

\begin{proposition}\label{readout}
The order $P$ of Lemma~\ref{common} is a feasible stamp order.
\end{proposition}

\begin{proof}
Take two distinct strip edges on the same page. They involve
four passes and their joins are at the same aligned end.
If the joins are on the left, use as a port in each pass the
cell in row $A$ of the last column of the first interior $\slot g$.
This is the final cell of that guard word. In row $A$ follow
each pass from its port to the outer left end. Two such paths
and their physical join in row $A$ form one path per strip edge.

In a single pass the last cell of the outer $\slot G$ is in
row $C$ and precedes the first cell of this $\slot g$, also in
row $C$, by the connecting arrow. By the group order in the
interior guard, all internal vertices of both paths are therefore
below all four ports. Both paths alternate between $H_0$ and $H_1$, and
all four port edges are on the same page, by alignment. Apply
Lemma~\ref{parity}.

For right joins use the row-$A$ cell in the first column of the
last interior $\slot G$. It is first in the guard word. Again
the row-$C$ arrow from this guard to the outer $\slot g$ puts
all cells of the latter after all of the former in that pass.
Now all four ports are below all internal path vertices. The
same lemma applies. At either end the order of the ports is the
restriction of $P$ or of its reverse, and reversal preserves
alternation. This proves the missing noncrossing condition.
\end{proof}

\section{Lifting an arbitrary solution}\label{sec:lift}

We construct a fold from any feasible stamp order $P$. This
also shows why the unequal widths in Table~\ref{tab:blocks}
do not limit the permutations that can be transmitted.

\subsection{A positive order for one test}
Use the same local pages for $\slot X$ and $\slot Y$. The first
internal longitudinal hinge of each row is on the locally even
page. Number $\slot X$ by $0,\ldots,41$ in row-major order and
$\slot Y$ similarly with $42$ added. The joint order, read from
left to right across successive lines, is
\begin{equation}\label{joint}
\begin{aligned}
 &70,28,14,56,57,60,63,17,20,21,16,62,61,15,\\
 &29,75,82,40,26,68,54,12,1,47,48,2,7,6,\\
 &3,49,46,43,44,45,50,4,5,8,11,53,67,25,\\
 &39,81,76,30,22,19,18,64,65,23,37,79,78,32,\\
 &33,36,35,34,31,77,80,38,24,66,52,10,9,51,\\
 &59,58,42,0,13,55,69,27,41,83,72,73,74,71 .
\end{aligned}
\end{equation}
It respects both blocks and has no crossings, including between
the two blocks. The restriction to the first and last columns is
\[
 (70,28,14,56,42,0)\quad (13,55,69,27,41,83).
\]
All twelve cells are exposed on the locally odd longitudinal
page, the free page at both ends of these even-width blocks.
These assertions are direct interval checks as detailed in
Section~\ref{sec:finite}. In row notation the first six are
$Y_C,X_C,X_B,Y_B,Y_A,X_A$ and the last six are
$X_A,Y_A,Y_B,X_B,X_C,Y_C$.

\begin{lemma}\label{expansion}
At a test slot one can order all its cells without crossings and
respect all its internal arrows so that the following hold.
\begin{enumerate}
\item The first-column groups are in row order $C,B,A$, and the
last-column groups in row order $A,B,C$. Inside each group the
order is $P$ for even aligned checkerboard parity and $\rev P$
for odd parity.
\item All first-column cells precede all last-column cells, and
all are exposed on the longitudinal page of the prospective joins.
\end{enumerate}
\end{lemma}

\begin{proof}
Cut $P$ just before the first member of $W_j$, or at the end if
$W_j$ is empty. Every member of
$U_j$ lies in the first part, every member of $W_j$ in the second.
Temporarily give the entire first part type $\slot X$ and the
second type $\slot Y$. In \eqref{joint} replace each cell by
its copies in the corresponding part, in the order of that part
or its reverse according to the aligned checkerboard convention.
An empty part contributes no copies. Each hinge joins opposite parities, so the copies of a single
hinge nest. Two distinct projected hinges on the same page have
distinct endpoints, so their disjointness or nesting is preserved.
Exposure is also preserved. As the slot starts at an odd column,
the displayed terminal lists give exactly the asserted groups.

It remains to change the appropriate copies to $\slot Z$. The
two identities behind this change can be read in
Table~\ref{tab:blocks}. Triple column $7$ of $\slot X$ or column
$1$ of $\slot Y$, retaining its transverse arrows on all three
columns and inserting two longitudinal digits $5$. Either operation
gives $\slot Z$. For each stamp needing the change, replace each
of its three affected cells by its three new copies at consecutive
ranks. In rows $A,C$ use increasing column order, in row $B$
decreasing order. The new longitudinal hinges have consecutive
endpoints. The three copies of each affected transverse hinge
nest because the orders at its ends are opposite. All other
hinges keep their pages and the order of their projected endpoints.
The replaced columns are internal, so the terminal properties
persist. Each change adds two columns and preserves all later
parities.
\end{proof}

\begin{proposition}\label{lift}
Every feasible stamp order lifts to a fold of the map
\eqref{layout} reading that order.
\end{proposition}

\begin{proof}
In a guard slot replace every cell of \eqref{guard} or of its
row reflection by all the copies, in order $P$ for even aligned
checkerboard parity and $\rev P$ for odd parity. The same nesting
argument proves correctness inside the slot. The terminals in
either column of a guard are exposed on its free longitudinal
page, since they form the first or last three cells of the
single-guard word. The two ends have different free pages.
Use Lemma~\ref{expansion} for test slots.

Concatenate these orders by slot, from aligned left to aligned
right. Across every cut between slots the two lists of terminals
occur in reverse order under the row-and-pass correspondence.
Indeed, the row orders are opposite and the column parity changes.
The $3p$ connecting intervals therefore nest. Their arrows point
forward. Exposure prevents interference with any private interval
of the slots. Two cuts separated by a slot have disjoint intervals
if the last terminals used at the first cut precede the first
ones used at the second cut. This holds for a test slot by
Lemma~\ref{expansion}, and for a guard slot the two pages are
different. More distant cuts have disjoint intervals.

Finally, add the physical joins between passes. They lie within
individual terminal row groups at the two outer ends. At a given
end and row the joins reproduce one page of the strip in order
$P$ or its reverse. They obey their assigned directions by the
checkerboard convention, and do not cross since $P$ is feasible.
The outer terminals are exposed on the join page, and the
connections at the other end of each outer guard use the other
longitudinal page. Thus every physical hinge has been accounted
for.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
By Propositions~\ref{readout} and~\ref{lift}, the map folds
exactly when the strip has a solution. Combine
Proposition~\ref{strip} with \eqref{width}. Renumbering the
variables that occur in the input gives $t\le3\ell$ even for sparse
binary names. One can form a $p\times T$ table of block choices
by setting all entries to neutral, then marking the incidences
in the tests. Its size and the time to list all incidences are
polynomial in the encoded input length. Each entry expands to
a bounded number of columns. After computing pass lengths one
can scan the table once per row, in the appropriate direction
for each pass, and convert arrows to labels. Layout indices
use $O(\log(t+\ell+2))$ bits. This gives a polynomial bit-time
reduction. Membership in $\NP$ was established in Section~1.
\end{proof}

\begin{corollary}\label{assignment}
In the reduction of Theorem~\ref{main}, choose a cell position
in any interior guard. For variable $i$, compare the copies at
that position in passes $10i+1$ and $10i+7$. Read true if the
first is lower at even aligned checkerboard parity, or higher
at odd parity. In each fold the resulting assignment is independent
of the guard and position. The set of assignments read from all
folds is exactly the set of satisfying assignments.
\end{corollary}

\begin{proof}
By Lemma~\ref{common}, each comparison reads whether the positive
signal precedes its variable threshold in $P$. By
Proposition~\ref{readout} and the decoding in
Proposition~\ref{strip}, this rule satisfies every clause.
It assigns false in the unused case where both signals are high.
Conversely, the templates for any satisfying assignment put just
the true signal below the threshold. Proposition~\ref{lift}
realizes that order.
\end{proof}

\begin{corollary}\label{larger}
For each fixed $m\ge 3$, recognition on $m\times n$ maps is
$\NP$-complete, as is recognition when both dimensions are input.
\end{corollary}

\begin{proof}
We recall the row extension from \cite{Notes}. Duplicate the
last row with its longitudinal directions. Direct the new
transverse hinges from old to new at even columns and from new
to old at odd columns. In a fold replace each old last-row cell
by the indicated pair of consecutive copies. The longitudinal
duplicates nest and the transverse edges have consecutive endpoints.
Conversely, restriction recovers a fold of the original. Iterate
and use the same permutation verifier.
\end{proof}

\subsection{A representation of simultaneous strip orders}
For a general input the orders on $A,B$ and on $B,C$ need not
combine, even if they agree on row $B$ \cite{Notes}. The earlier
shuffle constraints in \cite{Notes} use monotonicity within
gaps of the middle row. Here we give the redundant formulation
used for the formal bijection and differential checks. It separates the size
of a description from the cost of deciding feasibility.

\begin{proposition}\label{jointformula}
Let two strip orders agree on their common row. Full folds extending
both orders are in bijection with the satisfying assignments of
a formula on $n^2$ Boolean variables. With $N=3n$ and $M=5n-3$,
one may use $N^2+N^3+M+M^2$ clauses of at most three literals,
allowing constants and tautologies.
\end{proposition}

\begin{proof}
Write $R_{ab}$ for the assertion $a\ord b$. Use the given orders
wherever defined. The only missing pairs are across $A,C$.
Set $R_{A_i C_j}=z_{ij}$ and $R_{C_j A_i}=\neg z_{ij}$.
For each ordered pair $a,b$ impose $R_{ab}\lor R_{ba}$ if
$a\ne b$, and $\neg R_{aa}$ otherwise. For every ordered triple
include
\[
  \neg R_{ab}\lor\neg R_{bc}\lor R_{ac}.
\]
These clauses give precisely the strict total orders. Impose
$R_{ab}$ for each directed hinge $(a,b)$. For each ordered pair
of hinges $(a,b),(c,d)$ on the same page impose
\[
  \neg R_{ac}\lor\neg R_{cb}\lor\neg R_{bd}.
\]
Use a tautology for different pages. The last clauses exclude both
alternations by using both orders of the hinges. This proves the
count and the correspondence, since a full order determines every
$z_{ij}$.
\end{proof}

Leaving the strip comparisons free, with shared variables for
the common row, gives a polynomial-size existential description of
all attainable pairs of orders. By Theorem~\ref{main}, testing
nonemptiness of this family is $\NP$-complete. On the constructed
maps, even one permutation using $O(p\log(p+1))$ bits suffices
as a witness by Propositions~\ref{readout} and~\ref{lift}. This does not
determine the complexity of extending two \emph{specified} orders.

\section{Hardness with additional certificates}\label{sec:promises}

Agreement on the middle row is a natural condition for joining
two folds. We show that testing existence remains hard even if
such an agreement is given, together with considerably more
information. The extra orders below are witnesses to promises.
One rejects malformed certificates. The solution may use any order.

\begin{theorem}\label{promise}
Fix an integer $k\ge 2$. Recognition remains $\NP$-complete
when the input includes all three of the following certificates.
\begin{enumerate}
\item A total order of the cells respecting every label, and a
longitudinal hinge in row $C$. Every crossing of the order is
between that hinge and a hinge in row $A$ on page $H_1$.
\item A fold of the map obtained by interchanging mountain and
valley on the three hinges between one specified pair of consecutive
columns, with all other labels unchanged.
\item Folds of a prefix and suffix of the map whose union is the
whole map. The overlap has width at least
$n-\lfloor n^{1/k}\rfloor$. They induce the same total order on the
cells of the overlap.
\end{enumerate}
In particular, the first certificate supplies valid orders on
both two-row submaps that agree on the entire middle row, using
the original orientations.
\end{theorem}

\subsection{Separating two thresholds}
Write $a$ for the last stamp of the variable blocks and $b$ for
the first stamp of the clause blocks. Replace the subpath $a,z,b$
of Proposition~\ref{strip} by
\begin{equation}\label{bridge}
 a\longrightarrow D\longrightarrow x\longleftarrow y
 \longleftarrow u\longrightarrow v\longrightarrow b .
\end{equation}
Here $D$ is a run of $d$ new stamps in forward order, with $d$
odd and positive. This preserves the starting parity of each
block. Replace the test between thresholds by two tests
\begin{equation}\label{twotests}
 \{\text{clause thresholds}\}\ord\{y\},
 \qquad \{x\}\ord\{\text{variable thresholds}\},
\end{equation}
where $U\ord W$ denotes the test $(U,W)$. The edge $y\to x$
still puts every clause threshold below every variable threshold.
All other tests remain as before.

Let $V^-,C^-,V^+,C^+$ be the four lists in the construction of
Proposition~\ref{strip} after omitting $z$. Thus the minus lists
contain the low parts in block order, and the plus lists contain
the high parts in reverse block order. In particular $C^+=Jb$
for a list $J$. The letters $V,C$ in these lists refer to
variables and clauses. We concatenate lists by juxtaposition.

\begin{lemma}\label{threeorders}
The new strip has a feasible order if and only if the formula is
satisfiable. Independently of satisfiability, the following two
orders, made using arbitrary template choices, satisfy all but
one condition each.
\begin{align}
 P_0&=V^-\, V^+\, D\, C^-\, J\,u\,v\,b\,y\,x ,
   \label{badorder}\\
 P_1&=V^-\, D\,x\,V^+\, u\,v\,C^-\, C^+\, y .
   \label{fliporder}
\end{align}
The exception in $P_0$ is the second test in \eqref{twotests}.
In $P_1$ it is the direction of $y\to x$.
\end{lemma}

\begin{proof}
The old decoding proof applies. For a satisfying assignment
choose templates as before and use
\begin{equation}\label{normalorder}
 P_* = V^-\, D\, C^-\, u\,y\,x\,V^+\, v\,C^+ .
\end{equation}
This respects all directions and tests. In $P_0$ and $P_1$ every
variable stamp precedes every clause stamp, so all occurrence
tests hold. The assertions about the two exceptional conditions
follow by reading \eqref{bridge} and \eqref{twotests}.

We verify noncrossing. Within each bank of blocks the relative
orders are unchanged. The two banks occupy disjoint intervals
in $P_0,P_1$, and have the original relative order in $P_*$.
Consecutive stamps of $D$ have consecutive ranks. Apart from these
internal edges the new odd pairs are $aD$, $xy$, $uv$ and the
even pairs are $Dx$, $yu$, $vb$, using the appropriate end of $D$.
The pair $aD$ starts at an exposed terminal after the variable
joins. It can surround the high variable region in $P_0$, since
edges between variable parts are even. The pair $vb$ ends at
the exposed stamp $b$.

In $P_*$ the even pair $Dx$ surrounds $C^-$ and $uy$ inside
every even edge between variable parts. The pair $vb$ surrounds
the rest of $C^+$. The odd pair $uv$ surrounds $yx$ and $V^+$
inside every odd edge between clause parts. In $P_0$ the three
even pairs nest in the order $Dx,uy,vb$ from outside to inside.
The only clause stamp inside $uy$ is $b$, with no even edge into
its block. Both $uv$ and $yx$ have consecutive ranks. In $P_1$,
$Dx$ and $uv$ have consecutive ranks, $uy$ surrounds $vb$ and
the clause bank, and $xy$ surrounds $V^+$, $uv$ and the clause
bank. This accounts for both pages in all three orders.
\end{proof}

In particular, $P_1$ lifts to the second certificate. Reversing
a strip edge changes just the three physical joins of those passes.

\subsection{One exceptional hinge}
In the comparison window number $\slot{AXa}$ from $0$ to $47$
and $\slot{AYa}$ from $48$ to $95$ in row-major order. Consider
the following list.
\begin{equation}\label{onehinge}
\begin{aligned}
 &48,0,16,64,80,32,33,81,65,17,20,19,18,66,69,23,\\
 &24,72,71,70,86,54,55,56,8,7,53,50,2,3,4,5,\\
 &51,52,6,9,57,87,73,25,26,74,90,42,41,89,88,40,\\
 &45,93,77,29,13,61,60,12,28,76,92,44,43,91,75,27,\\
 &11,59,62,14,30,78,94,46,47,95,79,31,15,63,58,10,\\
 &22,68,67,21,1,49,37,83,84,38,39,85,82,34,35,36 .
\end{aligned}
\end{equation}
Its first six entries are the two initial columns. Entries
$72$ through $77$, numbered from zero, are the final columns
$47,95,79,31,15,63$. Both groups have the registration with the
$\slot Y$ pass first. All arrows are respected. Denote by $e_i$
the longitudinal hinge with endpoints $i,i+1$ within a row.
The complete list of crossings consists of $e_{39}$ with
$e_1,e_9,e_{49},e_{57}$. Each pair is on $H_1$. These finite
assertions follow by the same position checks as for \eqref{joint}
and are included in \path{reduction/promises.py}.

\begin{lemma}\label{exceptional}
The new map has the first certificate of Theorem~\ref{promise}. The order can be constructed in polynomial
time.
\end{lemma}

\begin{proof}
Use $P_0$ and the usual lift away from the exceptional test.
At that test only $x$ has type $\slot X$, and $x$ is last.
Give all other passes type $\slot Y$ temporarily. Expand the
$\slot Y$ pass of \eqref{onehinge} to all these copies, using
their order in $P_0$ at even checkerboard positions and the reverse
at odd positions. The window starts at even parity. Apply the
tripling of column $1$ of $\slot Y$ to obtain all required
$\slot Z$ copies. The proof of Lemma~\ref{expansion} shows that
the only crossings are copies of the four listed pairs.
There is just one copy of $e_{39}$, in row $C$ of the $x$ pass.
The partners of this hinge are all in row $A$. There are two
partners in each pass, since the tripling preserves both of the
participating longitudinal hinges. Neither terminal group was split.

For clarity, insert the rest of the map as follows. The initial
group consists of the last columns of the preceding $\slot G$
guards. Place all earlier material immediately before this group.
The final group consists of the first columns of the following
$\slot g$ guards. Insert \emph{all} later material immediately
after this group, before the remaining entries of the expanded
window. Both groups are consecutive in the window and their
orders match the usual lift. The orders on the two outside
portions, each including its common group, are valid by the
construction of Proposition~\ref{lift}. At each common group
the longitudinal edges entering and leaving it have opposite
pages. Its transverse edges lie entirely within the group.
A window edge missing the group either surrounds the entire
insertion or misses it, since there was no intervening window
vertex. Thus no additional crossing is introduced. In particular
the insertion at the final group need not be above every cell
of the window.
\end{proof}

\subsection{Two long overlapping folds}
Include only occurrence tests with a nonempty right side. Use $P_*$
with arbitrary choices in the templates. Keep the prefix
of passes through $D$ and the suffix starting with $D$. Every
occurrence test has its variable end only in the prefix and its
clause ends only in the suffix. For all other tests use the cut
of the full order as in Lemma~\ref{expansion}, restricted to each
submap. For an occurrence test, give every stamp in the prefix
the first type before tripling, and in the suffix cut just before
the first clause occurrence. The whole run $D$ precedes all
clause stamps, so it receives the first type in both orders.
Consequently the lifts on the two submaps agree on every cell
of the passes of $D$, including the tripled cells. The joins
retained on either side are noncrossing by Lemma~\ref{threeorders}
and its proof for $P_*$. A suffix retains the physical parities
since the deleted passes have even widths.

Let $B$ be the combined width of all passes outside $D$. It is
independent of $d$ and is at most $(10t+14\ell+4)(28+30T)$
for the new number $T$ of tests. No test uses a stamp of $D$,
so each such pass has width $28+30T$. Choose the least positive
odd $d$ for which
\[
 B^k\le n=B+d(28+30T).
\]
Then $B\le\lfloor n^{1/k}\rfloor$. Since $d\le 2B^k+1$, this
padding is polynomial for fixed $k$. The three
certificates and a proposed solution are verifiable in polynomial
time. The equivalences of Lemma~\ref{threeorders} and
Propositions~\ref{readout} and~\ref{lift} now prove
Theorem~\ref{promise}.

\section{Hardness with both seams fixed}\label{sec:fixed}

We next localize the input bits. Call the three longitudinal
hinges between columns $c,c+1$ the \emph{cut} at $c$. A switch
consists of two specified cuts. In state zero the first is all
mountain and the second all valley. State one exchanges these
labels. In particular the total number of mountains in each
row is unchanged.

\begin{theorem}\label{fixed}
For each $t\ge 1$ there is a polynomial-time constructible
three-row map of width $n_t=\Theta(t^6)$ with $(2t)^3$ independent
switches. All switch cuts are distinct and on $H_1$.
The map with all switches in state zero folds. On the family
obtained by varying $t$ and the switch states, deciding foldability
is $\NP$-complete. Both transverse seam strings, all labels on $H_0$
and all but $O(\sqrt{n_t})$ labels on $H_1$ are fixed by $t$.
\end{theorem}

The family is uniform. There is a single background for a given
$t$, and the switches can be set in any combination. The decision
input can still consist solely of the physical map.

\subsection{Forcing a variable}

\begin{lemma}\label{forced}
In Proposition~\ref{strip} choose any subset of the variables.
In each chosen variable block reverse the two arrows incident
with its threshold, keeping all tests. The resulting strip is
feasible exactly when the formula has a satisfying assignment
in which all chosen variables are true.
\end{lemma}

\begin{proof}
In a changed block the path contains $7\to6\to5$. The negative
signal is above its threshold. Hence no low clause signal can
use a negative occurrence of this variable. Assign it true, and
apply the original decoding rule to all other variables. As before,
a signal below the threshold of its clause must be linked to a
variable signal below the corresponding variable threshold. This
proves soundness without requiring the positive signal of a changed
block to be low.

Conversely, use the construction of Proposition~\ref{strip}.
For each changed block replace the template for true by
\[
  (0,3,2,1,4,9)\qquad (8,7,6,5).
\]
This interchanges $6$ and $8$. The last four arrows are now $9\to8\to7\to6\to5$.
All earlier arrows are unchanged.
On the odd page the pairs $(1,2),(3,4)$ are nested in the low
part and $(5,6),(7,8)$ are disjoint in the high part. The two
terminals remain exposed. On the even page $(0,1)$ encloses
$(2,3)$, and $(4,5)$ encloses both $(8,9)$ and $(6,7)$,
which are disjoint. The interblock argument still applies.
Neither exchanged stamp participates in an occurrence or threshold
test, and the order still begins with $0$.
\end{proof}

\subsection{Selecting clauses}

Fix a list of $m$ signed triples $L_j=(L_{j1},L_{j2},L_{j3})$
on $t$ variables. We want to impose exactly the clauses selected
by bits $b_j$. For each $j$ introduce a selector $e_j$ and a
new variable $h_j$. Replace the triple by the two fixed clauses
\begin{equation}\label{select}
 (\neg e_j\lor L_{j1}\lor h_j),\qquad
 (\neg h_j\lor L_{j2}\lor L_{j3}).
\end{equation}
Force $e_j$ true when $b_j=1$, using Lemma~\ref{forced}. For
$b_j=0$ leave $e_j$ free. In any satisfying assignment, $e_j$
true implies that the original triple is satisfied. Conversely,
set $e_j=b_j$ and take $h_j$ true exactly if $b_j=1$ and
$L_{j1}$ is false. This extends every solution of the selected
clauses to a solution of \eqref{select} with the required selectors.
It works also for repeated literals and tautologies.

Put the $m$ selectors first, then the $t$ original variables,
then the $m$ new variables. Use the grid construction with all
signed tests reserved. Write
\[
 t'=t+2m,\quad \ell'=2m,\quad T=3t'+\ell'+1,\quad W=28+30T .
\]
Every pass starts with even physical column parity. Its width
is $W$ less twice the number of tests in which its stamp occurs
on either side. In each variable block there are ten incidences
in its extremum test, one in the threshold test and two in the
signed tests. In a clause block the corresponding numbers are
fourteen, one and three. Thus
\begin{equation}\label{fixedsize}
 n=(10t'+1+14\ell')W-26t'-36\ell'.
\end{equation}
This count does not use the values of the bits.

Only joins can change. For a forward strip edge $i\to i+1$
the three labels at the join are mountain for even $i$ and valley
for odd $i$. Indeed, the left cell of a physical join is in
an odd column. The aligned end of the pass is odd for even $i$
and even for odd $i$, so the join rule of Section~\ref{sec:layout}
gives the assertion in all three rows. Reversing the edge
complements each label. The two changed edges for selector $j$
have indices $10j+6$ and $10j+7$, counting from zero. Thus $b_j$
controls precisely one switch. Its cut indices are
\[
  c_j=j(10W-26)+7W-19,\qquad c_j+W-4 .
\]
Indeed, the first seven stamps contribute nine test incidences
and stamp $7$ contributes two. All cuts are distinct since
successive passes have positive widths.

\begin{proof}[Proof of Theorem~\ref{fixed}]
List all $m=(2t)^3$ ordered triples of signed names.
Given a formula on $t$ variables, enable just the triples that
occur as clauses. Duplicate clauses may be ignored. Equations
\eqref{select} and~\eqref{fixedsize}, Lemma~\ref{forced} and the
two directions of the grid construction give a polynomial reduction.
The all-zero setting imposes no clause. The width is strictly
increasing in $t$ by \eqref{fixedsize} and is $\Theta(t^6)$.
Only $6m$ labels can vary. Family membership is itself testable in
polynomial time by finding $t$ from the width, constructing the
background, and comparing the fixed labels and each cut pair.
The ordinary order verifier proves membership in $\NP$.
\end{proof}

With the formula encoded by one presence bit for each triple,
this is a Boolean projection. Each output bit is constant, a
single input bit or its negation. Each input bit occurs six
times. The wiring is independent of the input values, and can
be written in polynomial time.

\begin{corollary}\label{tiny}
For every fixed integer $k\ge 2$ there is also a family with both
seams fixed by $t$ in which every varying label lies in the
first $\lfloor n^{1/k}\rfloor$ columns. Recognition remains
$\NP$-complete with all three certificates of Theorem~\ref{promise}.
The supplied suffix and its fold can be the same for all settings
at that size.
\end{corollary}

\begin{proof}
Apply the construction of Section~\ref{sec:promises} to
\eqref{select}, using the changed template in every forced block.
All other variable and clause templates may be fixed arbitrarily
in the auxiliary orders. The changed template has the same
exposed terminals and the same split into low and high parts,
so the proofs of Lemmas~\ref{threeorders} and~\ref{exceptional}
apply unchanged. For soundness use the decoding of
Lemma~\ref{forced}. For a satisfying assignment use the
corresponding templates in $P_*$.

The tests and pass lengths are independent of the settings.
The only varying labels are at joins strictly inside the variable
bank, before $D$. With $B$ as in Section~\ref{sec:promises}, they
lie within the first $B\le\lfloor n^{1/k}\rfloor$ columns.
For clarity one may take $d=2B^k+1$, which is odd, polynomial
in $t$ for fixed $k$ and satisfies the overlap inequality.
The family can again be recognized by generating the layouts
for $1\le t\le n$.

For the supplied suffix, fix the clause templates independently
of the mask. The order restricted to the suffix starting with $D$
is unchanged. At each variable extremum test the cut is before
all suffix passes, since there are other low stamps in the
variable block besides $0$. The variable thresholds are always
in $V^+$, so the cut for the second test of \eqref{twotests}
also has the same position after restriction. The other cuts
depend only on fixed clause choices and on the bridge.
Consequently the same order of all suffix cells works for
every setting.
\end{proof}

\subsection{Forcing either value with two cuts}

The previous switch enforces a clause in one setting and
leaves it optional in the other. A different block lets a single
switch specify a variable exactly. This difference will allow the
input bits of an arbitrary computation to be used directly.

\begin{theorem}\label{prescribe}
Let $F$ be any formula with $t$ variables and $\ell$ clauses of
three literals, and designate any subset of its variables as inputs.
There is a map of width
\[
  n=(10t+1+14\ell)W-26t-36\ell,\qquad
  W=28+30(3t+\ell+1),
\]
with a switch on $H_1$ for each input. It folds if and only if the
specified input values extend to a satisfying assignment of $F$.
Each input occurs in three labels as itself and in three as its
negation. No other labels depend on the inputs. Every setting is
locally admissible, meaning that at each interior vertex three
labels agree and the fourth is opposite.

Two distinct locally admissible labellings of equal width with
identical seams and the same mountain count in the first row
differ at six or more labels. Changing one input attains the bound.
\end{theorem}

\begin{proof}
Use all the tests of Proposition~\ref{strip}, reserving both signs.
The threshold and signals are still $7$ and $1,5$ respectively.
Only in a designated variable block replace the arrows by the
indicated word. The last two columns of the following table give
orders for the two settings.
\[
\begin{array}{c@{\qquad}c@{\qquad}l@{\qquad}l}
 \text{Bit}&\text{Arrows}&\text{Low part}&\text{High part}\\
 0&{+}{-}{-}{-}{+}{+}{+}{+}{-}&0,9,4,5,6,3&2,7,8,1\\
 1&{+}{+}{-}{-}{+}{-}{+}{+}{-}&0,1,4,3,2,9&6,7,8,5
\end{array}
\]
We first prove that the signal of a false literal cannot be low
in \emph{any} solution. For bit zero, suppose $1\ord7$. We have
\[
 4\ord3\ord2\ord1\ord7,\qquad 4\ord5\ord6\ord7 .
\]
Since $0$ is first, the edge $01$ on the even page forces
$5\ord1$ and $1\ord6$ by noncrossing with $45$ and $67$,
respectively. On the odd page $56$ cannot alternate with $34$
or $12$, so $3\ord5\ord2$. Now $45$ and $23$ alternate.

For bit one, suppose $5\ord7$. We have $1\ord2$, $4\ord3\ord2$
and $4,6\ord5$. Noncrossing of $45$ with $67$ forces
$6\ord4$. Now $56$ and $34$ force $3\ord5$, and $45$ and
$23$ force $2\ord5$. Noncrossing of $01$ with $67$ gives
$1\ord6$. This makes $12$ and $56$ alternate. Thus in Proposition~\ref{strip}
one can assign the designated bit even when both signals are
above the threshold. This occurs at bit one in the local order
$(0,9,6,7,8,1,4,3,2,5)$. The comparison in
Corollary~\ref{assignment} alone would then give zero.

Conversely, in each displayed order the true signal is low and
the false signal is above the threshold. Reading the adjacent
indices checks the arrows and noncrossing. The terminals are
low, in order and exposed on the odd page. Every edge between
parts is even. The concatenation in Proposition~\ref{strip}
therefore works without change.

Relative to one another the two arrow words differ just at edges
$1$ and $5$. For variable $i$, the two cuts in the physical
map are
\[
 i(10W-26)+2W-7,\qquad i(10W-26)+6W-17 .
\]
Indeed the first two stamps have three test incidences between
them and the first six have eight. Both edge indices are odd,
with opposite directions. The first cut is all mountain at zero
and all valley at one. The second is the reverse. The width
follows by the same count as in \eqref{fixedsize}.

For local admissibility, take the exclusive or of the four arrow
bits around a unit cycle. Passing to labels changes two of these
bits. Within a block the exclusive or is one by Table~\ref{tab:blocks}.
At a slot boundary the longitudinal bits agree and the transverse
bits differ. At a physical join the longitudinal bits alternate
and the transverse bits agree. Reflection leaves the check
unchanged. This proves the three-to-one rule.

Conversely, compare two labellings satisfying this rule and having
the same seams. At each cut, equality of the transverse bits
between the two maps implies that changing one longitudinal
label also changes the one in the adjacent row. Thus every
changed cut costs three labels. A single cut changes the first
row's mountain count. One bit flip attains the six-label bound.
\end{proof}

\begin{remark}
There is also a reason intrinsic to the strip for using two
edges. Consider an even block whose two terminals are exposed
on the odd page in a prescribed relative order. Close the path
on that page. No old edge can alternate with the closing edge,
since it would contain exactly one terminal. The signed sum in
the cycle argument of Lemma~\ref{gate} must be $2$ or $-2$.
These sums agree modulo four. Reversing one path edge changes
the residue, since the closing contribution is fixed. Hence the
two settings could not both be realized.
\end{remark}

\begin{corollary}\label{projections}
Every language in $\NP$ reduces to unrestricted three-row map
foldability by a projection. At each length both seams and all
of $H_0$ are fixed. Each bit of the original word occurs exactly
six times as in Theorem~\ref{prescribe}. The table specifying
the constant and variable labels can be generated in logarithmic
space from the length in unary.
\end{corollary}

\begin{proof}
Use the computation tableau in Section~\ref{sec:machine} for
a machine deciding the language. At input position $i$ introduce
a variable $x_i$. In place of the initial symbol clause for that
cell, for each $\epsilon=0,1$ require the initial symbol for
$\epsilon$ whenever $x_i=\epsilon$. These two implications
use only two literals each. Repeat literals to obtain triples.
The modified formula depends only on the input length. The proof
for the tableau now says that a setting of the $x_i$ extends to
a model exactly when the machine accepts that word. Apply
Theorem~\ref{prescribe} with precisely these variables designated.

The clock, tape window, variable numbers and clause count are
polynomially bounded. The formula can be listed with a constant
number of counters by the loops in Section~\ref{sec:machine}.
Reserve one tautological triple per input at the start, so even
first-occurrence numbering locates each such variable directly.
Use Proposition~\ref{uniform} for the layout, recomputing triples
as needed. In each designated block direct edge $3$ backwards.
For edges $1$ and $5$ emit references to the bit with the stated
signs. All these operations use logarithmic workspace.
\end{proof}

\subsection{A smaller fixed family for sparse formulas}

\begin{proposition}\label{routing}
For each $m=2^j$, $j\ge 0$, there is a fixed background
of width $\Theta(m^2\log^2(m+1))$ with
$O(m\log(m+1))$ switches as in Theorem~\ref{prescribe}.
The all-zero setting folds. Recognition on the resulting
family is $\NP$-complete, and any formula of at most $m$ triples can be
encoded by a setting in polynomial time in $m$ and the input length.
\end{proposition}

\begin{proof}
We encode the incidence data by switches of a permutation
network. We use the construction of Bene\v{s} \cite{Benes}.
For $N=4m$ wires use $K=N\log_2 N-N/2$ binary switches.
Two wires take one switch. For more wires, pair the inputs and
pair the outputs. One switch for each input pair sends a signal
to each of two networks on $N/2$ wires. One switch for each
output pair receives one signal from each network. This gives
the stated count by induction. To route any permutation, join
the input pairs to the output pairs according to the desired
wires. The bipartite multigraph is two-regular. Colour its cycles
alternately, assigning one colour to each smaller network.
This determines both outside stages and leaves a permutation
to route in each smaller network.

Use $N$ free Boolean signals. Between each consecutive pair
put an input bit requiring equality when set. For each switch of
the network take an input bit to select the straight or exchanged
connection, and two new variables for its output. The first $3m$
exits have a sign bit each. Take the exclusive or of each such
signal with its sign bit and impose one clause on each successive
triple of results. All gates have a fixed three-literal encoding.
For example, a literal $z$ requiring $a=b$ uses
\[
 (\neg z\vee\neg a\vee b),\qquad
 (\neg z\vee a\vee\neg b).
\]
Each switch needs four such conditional equalities, two for each
setting. Exclusive or uses four clauses forbidding the four
wrong rows of its truth table. Thus the fixed formula has
\[
  t=2N-1+3K+6m,\qquad
  \ell=2N-2+8K+13m .
\]

Pad the given formula to $m$ clauses by repeating a clause, using
a tautology for empty input. Sort its $3m$ occurrences by variable,
assign them to the first $3m$ input wires and set the equality
bits within runs of the same variable. The remaining $m$ wires are
unused. Route back to clause order and set the sign bits of
negative occurrences. Consistency within runs is now exactly
consistency of variable values. An assignment to the original variables therefore extends through
the network with exactly its literal values at the clause tests.
Conversely any satisfying extension supplies one value per run
and thus a satisfying assignment. When all control
bits are zero, setting every signal to true works.

Theorem~\ref{prescribe} gives the asserted width and switch
count. For hardness round the number of clauses up to a power
of two. To test family membership, generate the strictly increasing
widths up to the given one, then check the background and the
cut pairs. A stack verifies foldability in polynomial time.
\end{proof}

\section{Agreement near the ends and minimal obstructions}\label{sec:ends}

The large overlap in Theorem~\ref{promise} uses a long neutral run.
If the supplied suffix need not be independent of the switches, one
can make the number of omitted columns constant, without padding.

\begin{theorem}\label{ends}
Recognition is $\NP$-complete when the first two certificates of
Theorem~\ref{promise} are supplied together with folds of the first
$n-30$ and the last $n-30$ columns agreeing on all $n-60$ common
columns. The direct reduction has quadratic width. On its outputs no fold
of the whole map can induce this common order, even when the map
is foldable. Hardness also holds with the two seam strings fixed
by the number of variables, using the catalogue of
Theorem~\ref{fixed}. This second reduction uses $\Theta(t^6)$
columns for $t$ original variables.
\end{theorem}

\subsection{A test between the terminal stamps}
Start with the variable and
clause banks from Section~\ref{sec:strip}. Denote the first
and last stamps of the variable bank by $L,R$. Denote the first
and last stamps of the clause bank by $N,M$, respectively.
Remove $z$, reverse the \emph{path traversal} of the clause bank
and place it before the variable bank. Keep all arrows and
within-bank tests on the named stamps. Keep the occurrence tests
between banks as well. Introduce ten new stamps to connect the banks
and the two ends of the strip in the following path
\begin{equation}\label{endpath}
 x\to a\to f\to M\ \cdots\ N\gets h\to L\ \cdots\ R
 \to g_0\to g_1\gets g_2\to g_3\to b\gets y .
\end{equation}
Here and below the dots denote the interiors of the two banks.
The first clause-bank position has index $3$, and the variable
bank starts at $4+14\ell$. Traversing an even-sized bank backwards
preserves its edge parities when the starting parity is preserved.

Let $H_C,H_V$ be the sets of clause and variable thresholds,
respectively. Replace the threshold test by the four tests
\begin{equation}\label{endtests}
 x\ord y,\quad \{x,y\}\ord\{a,b\},\quad
 H_C\ord\{g_3\},\quad \{a\}\ord H_V.
\end{equation}
Place the test $x\ord y$ first in the list. On the even page
$x a$ and $y b$ must nest. Hence $b\ord a$, since
$x\ord y\ord a$ excludes $a\ord b$. The arrow $g_3\to b$
now implies the old threshold test, so decoding is sound.

Use the four lists $V^-,C^-,V^+,C^+$ of
Section~\ref{sec:promises}. Consider
\begin{equation}\label{endorders}
\begin{aligned}
 Q_* &= h\,V^-\,x\,g_0\,y\,C^-\,g_2\,g_3\,b\,g_1\,a\,V^+\,f\,C^+,\\
 Q_0 &= y\,x\,a\,g_2\,h\,V^-\,g_0\,g_1\,V^+\,f\,C^-\,C^+\,g_3\,b,\\
 Q_1 &= x\,y\,b\,a\,g_2\,h\,V^-\,g_0\,g_1\,V^+\,f\,C^-\,C^+\,g_3 .
\end{aligned}
\end{equation}

\begin{lemma}\label{qorders}
For a satisfying assignment and the corresponding templates,
$Q_*$ is feasible. With arbitrary template choices the sole
failure of $Q_0$ is the test $x\ord y$, and that of $Q_1$ is the
arrow $g_3\to b$.
\end{lemma}

\begin{proof}
Reading the lists checks the arrows and \eqref{endtests}. In
$Q_*$ the bank order gives the occurrence tests by the proof of
Proposition~\ref{strip}. In the other orders all variable stamps
precede all clause stamps.

Within a bank each order is unchanged. On the even page pairs
between parts of a bank run only from $V^-$ to $V^+$. On the
odd page they run only from $C^-$ to $C^+$. These pairs nest
within each bank. A pair contained in one part cannot alternate
with a new pair, since any new endpoint in that part is exposed
on the relevant page. This includes the two outer terminals of
each bank, which are missed by the interblock joins on their
free page.

For the remaining check number the pairs on each page from one,
in the order
\begin{align*}
 \text{even}\quad& xa,\ fM,\ hN,\ g_0g_1,\ g_2g_3,\ yb,\ V^-V^+,\\
 \text{odd}\quad& af,\ hL,\ Rg_0,\ g_2g_1,\ g_3b,\ C^-C^+ .
\end{align*}
The last symbol on each line represents any one pair between
parts. No new pair on that page has an endpoint within either
of those two parts. The following words record the pair numbers
in order of their endpoints.
\begin{center}
\begin{tabular}{ccc}
\hline
 & Even & Odd\\
\hline
$Q_*$ & $\bits{37146556417223}$ & $\bits{223364554116}$\\
$Q_0$ & $\bits{61153744722356}$ & $\bits{142233416655}$\\
$Q_1$ & $\bits{16615374472235}$ & $\bits{514223341665}$\\
\hline
\end{tabular}
\end{center}
Successive cancellations of adjacent equal symbols empty every
word. This proves noncrossing.
\end{proof}

\subsection{Reversing the order and repairing either end}
Before applying the grid construction, reverse \emph{all} strip
arrows and exchange the two sides of every test. Reversing a total
order is a bijection on the solutions of these two strips. This
operation preserves the physical stamp indices. In particular
$x$ is the first pass, and $y$ the last, with odd index.

\begin{proof}[Proof of Theorem~\ref{ends}]
By Lemma~\ref{qorders} and decoding, the strip is feasible
exactly when the formula is satisfiable. Propositions~\ref{readout}
and~\ref{lift} transfer this equivalence to the grid. With both
signs reserved there are $10t+14\ell+10$ stamps and $3t+\ell+4$
tests. Relative to Proposition~\ref{strip} the new tests use eight
additional incidences, so \eqref{width} gives
\[
 n=(10t+14\ell+10)(28+30(3t+\ell+4))-26t-36\ell-16.
\] The first test now asks
for $y\ord x$. In $\rev Q_0$ the last two stamps are $x,y$.
The only $\slot X$ pass of this test is $y$, and it is last.
Thus \eqref{onehinge} and the construction of
Lemma~\ref{exceptional} give the first certificate. The lift of
$\rev Q_1$ gives the second certificate after reversing the three
joins between $g_3$ and $b$.

For the prefix, replace the first test by
$(\varnothing,\{x,y\})$. For the suffix, replace it by
$(\{x,y\},\varnothing)$. Both modified strips admit $\rev Q_0$.
Their lifts have the original widths. In the first map only the
block of $y$ changes, from $\slot X$ to $\slot Y$. In the second
only that of $x$ changes in the other direction. Both blocks
start at aligned column $21$. In Table~\ref{tab:blocks} the two
longitudinal strings differ only at indices $1,3,4,5,6$, and the
transverse strings only at $2,3,4,5$. Each modification changes
sixteen labels. All their endpoints lie among the first thirty
physical columns at the respective end, since the pass of $y$
is reflected. Thus the appropriate restrictions are folds of
the original submaps.

For agreement, both lifts use temporary type $\slot X$ for all
passes other than $x,y$ at the first test. They differ only in
the temporary types of $x,y$ there. These two stamps are last
in $\rev Q_0$. Here is the finite comparison on \eqref{joint}.
Keep every cell of the first block and only the cells at columns
$0,9,10,11,12,13$ of the second. In this restricted word each
retained cell of the second block is immediately next to its
counterpart in the first, after it at even aligned checkerboard
parity and before it at odd parity. Indeed, the pairs of
indices are $j,j+42$ with $j\bmod14$ in the stated set, and
the parity is $\lfloor j/14\rfloor+j+1$ modulo two.
Consequently replacing the second block by the last two copies
of the first gives the same restricted order. Tripling the
ordinary copies is identical in both lifts. In fact the lifts
agree after discarding only columns $1$ through $8$ of the two
end test blocks. This includes agreement on the claimed overlap.

The copies for $x,y$ in row $B$ at aligned column $35$ belong
to the overlap. Their physical columns are $35$ and $n-36$, but both positions
have even \emph{aligned} checkerboard parity in the interior $\slot g$ after the test. The supplied common order
puts $x$ before $y$ there. By Lemma~\ref{common} a fold of the
input puts $y$ before $x$. Thus neither partial fold can extend.

Finally one may use \eqref{select} within the banks, with
Lemma~\ref{forced}. Changing the order of the banks preserves
their starting parities, and the last reversal just complements
the prescribed join directions. Only the two cuts of a selected
variable change, so the seams remain fixed. For an unforced
selector these cuts now read valley and then mountain in physical
order. List the right cut first to use the switch convention of
Section~\ref{sec:fixed}. The changed template
has the same terminal exposures and the same parts, and
Lemma~\ref{qorders} applies. The catalogue family can be
recognized by generating the layouts for $1\le t\le n$ and
checking the fixed labels and paired cuts. All three certificates
are polynomially checkable.
\end{proof}

\subsection{Two corners}

We can confine all crossings of a supplied order to hinges at the
two bottom corners. We use the inherited orientation throughout. When
a subrectangle is renumbered, a translation of odd checkerboard
parity requires reversing the order to restore the convention of
Section~1. Permuting the page names has no effect.

\begin{theorem}\label{corners}
Recognition remains $\NP$-complete with the following certificates
supplied together.
\begin{enumerate}
\item A total order respecting all labels, with exactly two
crossing pairs. One consists of the longitudinal hinges at the
two bottom corners, the other of the transverse hinges there.
\item A fold of the bottom two rows.
\item Folds after reversing the labels on both hinges incident
to the left bottom corner, to the right bottom corner, or to both.
In each case the order of the other cells is unchanged from the
first certificate.
\item A fold after reversing the three labels across a single cut.
\end{enumerate}
The direct reduction has quadratic width. Hardness persists with
both seams fixed by the variable count as in Theorem~\ref{fixed}.
\end{theorem}

Deleting either corner from the first order gives a fold. The two
restrictions agree on all $3n-2$ common cells. In particular the first
and last $n-1$ columns have folds agreeing on the $n-2$ common
columns. Every proper subrectangle folds. Indeed, a full-width
proper subrectangle is contained in the top or bottom two rows,
and the top two rows inherit a fold from the first order. We do
not require the supplied bottom two rows to agree with this
restriction on the middle row.

On the negative instances of the reduction the Hamming distance
to a foldable labelling is exactly two. Certificate (3) gives
the upper bound. For the lower bound, every $2\times2$ submap folds. Apply the alternating cycle argument
of Lemma~\ref{gate} to its four hinges, coloring the even cells black.
The sum is the number of mountains minus the number of valleys.
Changing one label violates the resulting three-to-one condition
in some such square, since every hinge belongs to one.

\begin{table}[ht]
\caption{Initial blocks for Theorem~\ref{corners}.}
\label{tab:heads}
\centering
\begin{tabular}{ccll}
\hline
Block & Width & Longitudinal & Transverse\\
\hline
$\slot D$ &5&$\bits{4550}$&$\bits{10003}$\\
$\slot I$ &3&$\bits{10}$&$\bits{203}$\\
$\slot J$ &3&$\bits{40}$&$\bits{103}$\\
\hline
\end{tabular}
\end{table}

Use the reversed strip of Theorem~\ref{ends}, omitting just the
test $y\ord x$. Replace the first $\slot G$ of \eqref{layout}
by the \emph{head} $\slot I$ on $y$, $\slot J$ on $x$ and
$\slot D$ everywhere else (Table~\ref{tab:heads}). Keep digit $7$
at the next boundary. All heads start at even parity and end in
column type $\slot A$. The passes still have even width. With
both signs reserved there are $3t+\ell+3$ remaining tests, with
$13t+18\ell+6$ incidences. The width is
\begin{equation}\label{shortwidth}
 n=(10t+14\ell+10)(26+30(3t+\ell+3))-26t-36\ell-16.
\end{equation}
Indeed the initial block saves two columns in every pass, and
another two in each of the end passes.

\begin{lemma}\label{shortends}
On windows starting at even parity the following hold.
\begin{enumerate}
\item In two copies of $\slot{DgA}$ joined at the left as in
Section~\ref{sec:layout}, the guards $\slot g$ are registered
in the strip direction.
\item On $\slot{IgA}$ and $\slot{JgA}$ it is impossible for the
copies of $\slot g$ and also those of $\slot A$ to be registered
with the $\slot J$ pass first.
\item Take four copies of $\slot{DgA}$ numbered $1,2,3,4$, with
each cell of the guard word replaced by its four copies in that
order at even checkerboard parity and the reverse order at odd
parity. Then left joins for $1\to3$ and $2\to4$ are impossible.
\end{enumerate}
\end{lemma}

The finite refutations are specified in Section~\ref{sec:finite}.

\begin{proof}[Proof of Theorem~\ref{corners}]
The stamp indices of $x,y$ are zero and the final odd index.
Hence each left join connects two heads $\slot D$. By part~(1)
it gives registration at the first interior $\slot g$. From the
right the argument of Lemma~\ref{common} goes through to that
same guard, since the column immediately preceding it still
has type $\slot A$. The rest of the proof of that lemma gives
a permutation respecting every arrow and remaining test. The
next $\slot G$ starts with the single column in part~(2), so
$y\ord x$ holds as well.

For right joins use the paths in Proposition~\ref{readout}.
If two left joins project to alternating pairs, number the four
passes in permutation order. Since the permutation respects the
arrows, the strip edges are $1\to3$ and $2\to4$, contrary to
part~(3). This recovers all strip constraints.

For the converse and the certificates, we specify four orders of
heads. Each displayed sequence of block names gives the order of
the parts into which we split the stamp list. Use one representative
block per part. Number its cells in row-major order, starting at
zero for the first block and continuing from block to block.
The following order is for $\slot{DIDJD}$.
\begin{equation}\label{headgood}
\begin{aligned}
 &4,17,28,41,52,57,44,33,20,9,14,23,38,47,62,34,45,\\
 &58,59,60,61,46,35,36,37,22,10,11,12,13,8,7,6,1,\\
 &0,5,2,19,32,31,30,43,56,55,54,49,50,51,40,25,\\
 &24,39,48,53,42,29,18,15,26,27,16,3,21 .
\end{aligned}
\end{equation}
For this list include three left joins from the third block to
the fifth, directed forward in rows $A,C$ and backward in row $B$.
For the remaining lists use only internal hinges.
The next two orders are for $\slot{DJI}$.
\begin{equation}\label{headnear}
\begin{aligned}
 &4,17,26,29,20,9,14,23,32,21,31,22,10,11,12,13,8,\\
 &7,6,1,0,5,2,19,28,27,24,25,16,15,18,3,30 .
\end{aligned}
\end{equation}
\begin{equation}\label{headlower}
\begin{aligned}
 &4,17,26,29,20,9,14,10,11,12,13,8,7,6,1,0,2,\\
 &3,5,23,21,22,19,16,15,18,32,31,28,27,24,25,30 .
\end{aligned}
\end{equation}
The last order is for $\slot{DIJ}$.
\begin{equation}\label{headflip}
\begin{aligned}
 &4,17,26,29,20,9,14,23,32,30,31,22,10,11,12,13,8,\\
 &7,6,1,0,5,2,19,28,25,24,27,18,15,16,3,21 .
\end{aligned}
\end{equation}

Here are the finite checks, obtained by comparing positions.
In \eqref{headlower} discard row $A$ and its incident hinges.
In each list the final columns are exposed on $H_0$ and appear
by row in order $A,B,C$ with the omitted row skipped. Within a
row they follow block order, reversed in $B$. Every arrow holds.
Only \eqref{headnear} has crossings, precisely
\[
 (21,22)\ \text{with}\ (31,30)\quad\text{on }H_0,\qquad
 (21,18)\ \text{with}\ (27,30)\quad\text{on }V_1 .
\]
The cells $21,30$ are the two bottom corners after placement.
Reverse the arrows incident to $21$ and move it immediately
before $30$, or reverse those at $30$ and move it immediately
after $21$. For both reversals exchange their positions.
All three resulting lists are crossing-free with the same
terminal properties and satisfy the changed arrows.

To expand a list, replace each cell by the copies in its part,
in part order or its reverse according to aligned checkerboard
parity. Copies of an internal hinge nest. All internal intervals
whose projections have distinct endpoints keep their relative
order. On $H_1$ add the left joins for strip edges within a part.
Each lies in a single group of copies of a first-column cell, so
it cannot cross an internal head hinge. Within a group these joins
are noncrossing by the strip order. The terminal properties let us
continue with the usual lift of Proposition~\ref{lift} from the
first $\slot g$ onward. In particular, all connections from the
heads to this guard use $H_0$.

For a satisfying assignment split $\rev Q_*$ immediately before and
after each of the three consecutive stamps $y,g_0,x$. Thus the
five parts are the initial list, $y$, $g_0$, $x$, and the final
list, in that order. Use \eqref{headgood}. The only odd-page
strip edge between parts is $g_0\to R$, with $R$ in the final
part. This follows from the odd pairs in Lemma~\ref{qorders}.
The three extra joins in \eqref{headgood} represent just this
edge. Choose the copy for $R$ in each target group. All intervals
with disjoint projected endpoints remain noncrossing. A join
within that group could cross the extra join only by straddling
the copy for $R$, which would already alternate with $g_0 R$
in the strip. This proves completeness.

For $\rev Q_0$ the final stamps are $x,y$. Take the preceding
stamps as one part and use \eqref{headnear} or \eqref{headlower}.
All odd-page pairs lie in the first part, and the corner blocks
are singletons. These lists give certificates (1)--(3), using the
specified moves for (3). For $\rev Q_1$ the final stamps are
$y,x$. Use \eqref{headflip} after reversing the three joins at
$g_3 b$. This gives (4).

In row $B$ the first cells of $\slot g$ on $x,y$ are in physical
columns $3,n-4$. Both have even aligned checkerboard parity.
Their order in (1) places $x$ first, whereas any solution puts
$y$ first. Thus even the order on the $n-2$ common columns
cannot be extended on these outputs.

All witnesses can be produced in polynomial time using arbitrary
templates in $Q_0,Q_1$, and can be checked directly. For fixed
seams apply the selectors as for Theorem~\ref{ends}. No head
depends on a switch and no switch touches an end pass.
\end{proof}

\subsection{Recognizing minimal obstructions}

Call a map \emph{minimal} if it has no fold but every proper
nonempty contiguous full-height submap folds. Earlier examples
\cite{Notes} show that at one width there can be exponentially
many minimal maps. We can now classify the decision problem for
this property. Recall that $\mathsf{DP}$ consists of intersections
of a language in $\NP$ and a language in $\mathsf{coNP}$
\cite{PY}.

\begin{theorem}\label{minimal}
Recognizing minimal three-row maps is $\mathsf{DP}$-complete.
The same holds when all proper subrectangles are required to fold.
Both conclusions hold even with the two seam strings and page
$H_0$ fixed at each constructed width.
\end{theorem}

\begin{proof}
Nonfoldability is in $\mathsf{coNP}$. For the other condition it
suffices to supply orders for the maximal proper rectangles,
at most four, by restriction. This proves membership.
For hardness take two three-literal formulas $F,K$ and ask whether
$F$ is satisfiable and $K$ unsatisfiable. This problem is
$\mathsf{DP}$-complete directly from the definition and completeness
of $\SAT$, by reducing the two membership tests separately.

We first give a strip for $F$ whose path has odd size and whose
two terminals can be first and last in a solution. Use the banks
and tests of Proposition~\ref{strip}, with the clause bank traversed
backwards. In place of $z$ take three stamps with connections
\[
 R\longrightarrow z_1\longrightarrow z_2\longrightarrow z_3
 \longrightarrow M ,
\]
where $R,M$ are the last stamps of the respective banks in their
original traversals. The path starts at $L$ and finishes at $N$.
Its size is $10t_F+3+14\ell_F$. The clause bank again starts at
an odd index. The original tests give soundness. For a solution
of $F$ use
\begin{equation}\label{insertion}
 V^-\,z_1\,C^-\,z_2\,V^+\,z_3\,C^+ .
\end{equation}
The bank orders and all comparisons are preserved. On the odd
page $Rz_1$ meets the exposed last variable terminal, and $z_2z_3$
lies inside every pair between clause parts. On the even page
$z_1z_2$ lies inside every pair between variable parts, and $z_3M$
meets the exposed terminal of the first block in $C^+$. Neither
terminal is covered by a join between blocks. This accounts for
all four added edges. The first and last ranks are $L,N$.

In the path \eqref{endpath} for $K$, before the reversal, replace
the stamp $f$ by this entire strip for $F$, using its own tests.
Connect $a$ to its first stamp and its last stamp to the next
outer stamp, retaining the two arrow directions. The replaced
stamp belongs to no test and has even index $2$. Inserting an
odd number of stamps there preserves every relevant page parity.
Reverse all arrows and tests together as before, omit the single
outer test $y\ord x$, and use the heads of Theorem~\ref{corners}.

If $F$ is satisfiable, substitute \eqref{insertion} for $f$ in
$Q_0$ of the outer strip. No pair internal to the inserted order
can alternate with an outside pair, since the inserted ranks form
an interval and the attachment points are its extremes. The two
attaching edges use different pages. The substitution leaves
all comparisons outside the insert unchanged. The construction
of Theorem~\ref{corners} therefore gives folds of every proper
subrectangle. If $K$ is also satisfiable, substitute in $Q_*$
instead to get a full fold. The inserted list stays in a single
part of the head construction in both cases.

Conversely, consider the proper full-height interval consisting
of just the inserted passes. Each has head $\slot D$ and all the
passes are complete. The tests for $K$ have only neutral blocks
there. Registration and noncrossing of the projected joins follow
exactly as in Theorem~\ref{corners}, using parts (1) and (3) of
Lemma~\ref{shortends}. No terminal comparison is needed. Reversing
the resulting order solves the inserted strip, so $F$ is
satisfiable. For a fold of the whole map, the same projection
also recovers $y\ord x$. All bank constraints and the even-page
pairs $xa,yb$ for $K$ survive the insertion. They imply the
threshold test as in \eqref{endtests}, proving satisfiability of
$K$. Thus the proper intervals all fold if and only if $F$ is
satisfiable, and the whole map folds exactly when both formulas
are satisfiable. This proves the required reduction for either
definition of minimality.

The direct width is quadratic. In \eqref{shortwidth} take
$t=t_F+t_K$, $\ell=\ell_F+\ell_K$, change the constant $10$
in the pass count to $12$ and the constant $3$ in the test count
to $4$. Finally, give both formulas the same variable bound and
use two independent copies of the catalogue of
Theorem~\ref{fixed}. The forced template keeps the terminal
properties of \eqref{insertion}. All varying labels are at the
paired cuts inside the two variable banks, on $H_1$. The family
is recognizable by the same polynomial generation test.
\end{proof}

\section{The size of a representation by decomposable circuits}\label{sec:circuit}

To make the representation question precise, fix a set of ordered
pairs of distinct cells. Read one bit per pair, indicating whether
the first cell precedes the second. Consider the Boolean function
whose models are the vectors obtained from all folds of a specified
map. Proposition~\ref{jointformula} and its proof give a short
existential formula for this function, by keeping comparisons as
variables and quantifying those outside the readout. We now give
an unconditional size bound for a representation that permits
efficient testing of nonemptiness.

A circuit in \emph{decomposable negation normal form} (DNNF)
has constants and literals at its inputs, and conjunction and
disjunction gates. At every conjunction the inputs use pairwise
disjoint variable sets \cite{Darwiche}. Size counts gates and wires. Satisfiability can be computed
bottom up, since the choices at a conjunction are independent.
Conditioning some inputs to constants preserves this form.
So does existential quantification, without increasing size.
Replace both polarities of each forgotten variable by true.
This works by induction because quantification distributes over
disjunction, and at a conjunction witnesses on disjoint variable
sets can be combined.

\begin{theorem}\label{dnnf}
There are fully labelled three-row maps of unbounded width $n$,
with both seam strings constant, for which $O(n)$ comparisons
require DNNF size $2^{\Omega(n)}$ to describe their attainable
vectors. The comparisons can be confined to the middle row, or
can all be between rows $A$ and $C$. The lower bound allows
existentially quantified auxiliary variables. For any three-row map of
width $n$ even the set of all comparison vectors has a DNNF of
size $2^{O(n)}$.
\end{theorem}

\begin{proof}
We use the three-lane construction of \cite{Notes}, previously
used for the extension complexity of the comparison polytope.
We give details since here we will simply fix some of the
comparison bits.

Use $n=32k$. Mark columns $16j$ for $0\le j<2k$. In all three
rows the longitudinal arrows point right at column $c$ if
$c\bmod16<8$, and left otherwise. Both transverse arrows point
downwards in even columns and upwards in odd columns. Thus each
seam has constant mountain--valley label.

We can put the marks on arbitrary lanes $2,4,6$, ordering first by
lane and then by increasing physical index. To see this, consider
a walk on the integers with steps of size one. A step represents
one column, and its lane is the larger of its two heights.
Order the steps by lane, with ties in increasing physical order
on even lanes and decreasing order on odd lanes.

This gives a noncrossing strip. A hinge between steps meeting
at height $h$ has endpoints on lanes $h,h+1$ or on just one of
these lanes. Hinges on the same page have meeting heights of
the same parity. Different such heights give disjoint lane sets.
At the same height an interval in a single lane has consecutive
endpoints, and intervals spanning both lanes nest by the opposite
tie orders. Replace each column by its three cells in row order
$A,B,C$ for even columns and $C,B,A$ for odd columns. The three
copies of each longitudinal hinge nest, and transverse hinges
remain within column groups.

Begin with a downward crossing of the first marked lane. From
a downward crossing of $p$ to the next marked lane $q$, recross
$p$ upwards and ascend to lane $9$. At lane $8$ insert $p-2$
extra crossings of that lane. Then descend from lane $9$ through
lane $q$, inserting $q-2$ extra crossings of lane $9$ on the
way. Each insertion length is even. Each sweep adds eight
steps, increasing in the layer order on the ascent and decreasing
on the descent. Indeed, ties occur on even lanes during the
ascent and on odd lanes during the descent. For the last fifteen columns start one further
pair of sweeps, say to $q=4$, and truncate. This gives precisely
the fixed arrows above.

Let $G$ be a simple graph on $k$ vertices numbered from zero.
Use marks $s_i,t_i$ at columns $32i,32i+16$ respectively.
Use row $B$ for both marks, or row $A$ for $s_i$ and row $C$
for $t_i$. Read $z_i=[t_i\ord s_i]$ and, for each edge $ij$,
read both comparisons
\[
 t_i\ord s_j,\qquad t_j\ord s_i .
\]
Condition the latter two bits to be true for every edge. The
remaining vectors $z$ are exactly the vertex covers of $G$.
Indeed, $z_i=z_j=0$ would give a cycle on the four marks.
Conversely, for each vertex in a given cover put $t_i$ on lane
$2$ and $s_i$ on lane $6$. For other vertices put both marks
on lane $4$, where $s_i$ precedes $t_i$. All edge comparisons
hold, as every edge meets the cover.

We need bounded-degree graphs whose vertex-cover functions
$\bigwedge_{ij\in E(G)}(z_i\lor z_j)$ require DNNF size
$2^{\Omega(k)}$. This is the graph CNF lower bound of Bova,
Capelli, Mengel and Slivovsky \cite[Theorem~4]{BCMS}. We include
the argument, making the variable sets at disjunctions explicit.

Take $k\ge6$ divisible by six. There is a simple graph of maximum
degree at most $98$ such that every two disjoint sets of at least
$k/6$ vertices have an edge between them. Start with a cycle, take
$48$ independent uniform permutations, and join each vertex to
its images, ignoring loops and repetitions. For two fixed sets
$U,W$ as above, one permutation maps $U$ entirely outside $W$
with probability at most
\[
 (1-|W|/k)^{|U|}\le \exp(-k/36).
\]
There are at most $3^k$ choices of the two sets and
$3^k\exp(-48k/36)<1$. Fix such a graph. Across any cut with
both sides of size at least $k/3$, a maximal matching of crossing
edges has size at least $k/6$. Otherwise the unmatched vertices
contradict the property of the two sets.

In a DNNF for this function let the support of a gate be the set
of variables occurring below it. Make conjunctions binary. At
each disjunction give all inputs the same support by conjoining
to each input a tautology $z_i\lor\neg z_i$ for each missing
variable in the union. This preserves decomposability and
multiplies size by at most $O(k)$. The output uses all variables,
since each vertex has a neighbor.

For any cover start at the output. At a disjunction choose any
true input and at a conjunction follow a child of largest support.
Stop when the support first has size at most $2k/3$. Its size
is at least $k/3$ since a step loses at most half the variables.
For a possible stopping gate let $S$ be its support. Among covers
that can reach this gate we may take the bits on $S$ from one
cover and the remaining bits from another, obtaining a cover.
Indeed the gate stays true by the first assignment. Each
conjunction on the second path has its other input supported
outside $S$, so truth propagates up to the output. Thus for each
edge across the cut some endpoint is always set to one among
these covers. The matching therefore forces at least $k/6$
distinct vertices to belong to every cover reaching the gate.

For a uniform random cover, specifying that $r$ distinct vertices
are included has probability at most
$(1-1/(1+2^{98}))^r$. In fact, the complement is a uniform
independent set. After requiring it to miss some vertices, it is
uniform on the remaining induced graph. For any remaining
vertex, map independent sets missing it to sets containing it by
deleting its neighbors and adding the vertex. There are at most
$2^{98}$ preimages. This proves the probability estimate one
vertex at a time. Each gate therefore accounts for an exponentially
small fraction of covers, proving the size bound.

Applying this bound to the conditioned readout uses just
$k+2|E(G)|=O(k)$ bits before conditioning and proves the two
lower bounds.

For the upper bound, encode each matching on the $3n$ ranks by
opening, closing and unused symbols. Noncrossing determines the
pairs by last-in first-out matching. From the rank of the first
cell one can trace the prescribed pages through the connected
grid, since there is at most one partner per page. Thus the
number of folds is at most $3n\cdot 3^{12n}$. A disjunction
of one complete assignment per fold gives the upper bound.
\end{proof}

The lower bound also applies to a description containing all
comparisons of the indicated kinds, since unwanted bits can be
forgotten. For the particular truth readout of
Corollary~\ref{assignment}, using the same graph CNFs and repeating
one literal per clause gives the lower bound $2^{\Omega(\sqrt n)}$.
Here $n=\Theta(k^2)$ by \eqref{width}. Conversely, a disjunction over
assignments uses $2^{O(\sqrt n)}$ size for that readout since the
width is at least quadratic in the number of variables.
These bounds concern specified coordinates and the DNNF model.
They do not apply to arbitrary encodings or to a procedure that
seeks just one fold.

\begin{remark}
The equalization at disjunctions addresses a distinction in
\cite[Lemma~1]{BCMS}, version~3. The support below a gate can
be larger than the variables in a particular accepting subtree.
For example, take the cube graph, with bipartition
$\{1,2,3,4\},\{5,6,7,8\}$. To a positive disjunctive normal form
listing its vertex covers add the disjunct
\[
 z_1\land\bigl(z_2\land\bigl(z_3\land
 (z_4\lor ((z_5\land z_6)\land(z_7\land z_8)))\bigr)\bigr).
\]
This preserves the function, since the disjunct requires one
entire part. Use binary gates throughout and distinct leaves for
each occurrence. This is a positive, constant-free DNNF. The
certificate choosing this disjunct and the $z_4$ branch meets
only gates of support sizes $1,5,6,7,8$. The indicated lemma
would give a size in $[2,4]$ for this cubic graph. The argument
above obtains the exponential bound after padding the disjunctions.
\end{remark}

\subsection{Time bounds under a sparse satisfiability hypothesis}

For completeness we give the quantitative consequences of the
width estimates. Use the following explicit form of the sparse
exponential time hypothesis, related to the sparsification lemma
of Impagliazzo, Paturi and Zane \cite{IPZ}. For some constant $C$,
there is no deterministic $2^{o(t)}$ time algorithm for $\SAT$
on $t$ indexed variables with at most $Ct$ clauses.

\begin{corollary}\label{eth}
Under this hypothesis the unrestricted three-row problem has no
deterministic $2^{o(\sqrt n)}$ time algorithm. The same bound holds
with the certificates of either Theorem~\ref{ends} or Theorem~\ref{corners}. There is no
deterministic $2^{o(n^{1/6})}$ time algorithm on the family of
Theorem~\ref{fixed}. On the family of Proposition~\ref{routing}
there is no deterministic $2^{o(\sqrt n/\log n)}$ time algorithm.
\end{corollary}

\begin{proof}
On these formulas all the direct reductions have $n=O(t^2)$
and the catalogue reduction has $n=O(t^6)$. For the network
construction, $m=O(t)$ and $\sqrt n/\log n=O(m)$.
In each case constructing the input
including any required orders takes polynomial time. Each proposed running time would thus give a deterministic
$2^{o(t)}$ time algorithm for the sparse formulas, contrary to
the hypothesis.
\end{proof}

\section{Finite verification}\label{sec:finite}

We give the exact calculations for Lemmas~\ref{finite}
and~\ref{shortends}. Their sizes
are independent of the formula and of the final map. They are
proof obligations for the fixed blocks, never calls to a solver
in the reduction.

\subsection{Orders as clauses}
For each pair of distinct cells use a Boolean comparison $[a<b]$
with $[b<a]=\neg[a<b]$. Within a window use row-major indices
and offset each new pass by the number of preceding cells.
For every unordered triple $a<b<c$ of \emph{indices}, include the
two clauses
\[
 [a<b]\lor[b<c]\lor[c<a],\qquad
 [a<c]\lor[c<b]\lor[b<a].
\]
Here the bracketed inequalities concern ranks. The clauses forbid
the two directed triangles, hence make the comparison tournament
transitive. For a hinge $(a,b)$ include $[a<b]$. For each ordered
pair of distinct directed hinges $(a,b),(c,d)$ on the same page,
include
\begin{equation}\label{crossclause}
 [c<a]\lor[b<c]\lor[d<b].
\end{equation}
This excludes precisely the indicated alternating order in one
direction. For a required word $b_1,\ldots,b_s$ include its
$s-1$ consecutive inequalities. For a forbidden word include
the single clause $\bigvee_{i<s}[b_{i+1}<b_i]$.
Thus a satisfying assignment of the full formula and a valid
order obeying these word conditions are equivalent. For a
refutation one can use any subset of the clauses.

\subsection{The instances}
For each window form its edges from Tables~\ref{tab:blocks}
and~\ref{tab:heads} with
digit $7$ at every interblock boundary. Number longitudinal pages
by the parity of the local column on the left. For registration
of copies $x,y$ at a slot, let $R(x,y;\delta)$ be the paired
word in the definition of registration, using parity $r+c+\delta$
with $c$ the column in the whole window. The bit $\delta$ is
the aligned parity of the window start. Swapping $x,y$ toggles
it. The two passes in a window can have different widths
but their corresponding terminal columns have equal parity.
The following instructions specify all refutations.

\begin{proof}[Proof of Lemmas~\ref{finite} and~\ref{shortends}]
\emph{Uniqueness.} For a single $\slot G$ forbid \eqref{guard}.
The formula is unsatisfiable. Directly checking \eqref{guard}
shows existence. Reflecting rows exchanges the transverse pages,
giving the statement for $\slot g$. Henceforth, in the two-pass
tests we include the individual guard words as required words.

\emph{Registration with a common pass.} Use three copies
$x,y,z$ of $\slot G$. Require $R(x,y;i)$ and $R(z,y;j)$,
and forbid both $R(x,z;0)$ and $R(x,z;1)$, in separate clauses.
The three choices $ij=00,01,11$ suffice by exchanging $x,z$.
Reflection and, if necessary, simultaneous exchange of longitudinal
pages give the other guard.

\emph{End joins.} Use two copies of $\slot{Gg}$. For
$c=0$ and $c=13$ in turn add the three edges between columns $c$
on page $H_1$, from copy $x$ to copy $y$ for $r+c$ even and in
the reverse direction otherwise. Forbid $R(x,y;0)$ in the guard
at the joined end. Swapping the two copies handles the opposite
strip direction.

\emph{Propagation.} In each row of Table~\ref{tab:windows}
require $R(x,y;\delta)$ at the source guard and forbid it at
the target guard. In the last two rows choose $D$ and $E$
independently from $\{\slot X,\slot Y,\slot Z\}$. Interchanging passes
therefore covers the other order of registration. A window
starting at odd parity exchanges both passes' longitudinal
pages, preserving all tests. Row reflection in the first two
rows gives the other two direct transitions, with the change
of starting parity absorbed by interchanging copies.

\begin{table}[ht]
\caption{Propagation windows. Source and target name guard slots.}
\label{tab:windows}
\centering
\begin{tabular}{ccccc}
\hline
Pass $x$ & Pass $y$ & Source & Target & $\delta$\\
\hline
$\slot{GgA}$ & $\slot{GgA}$ & $\slot G$ & $\slot g$ & 0\\
$\slot{aGg}$ & $\slot{aGg}$ & $\slot g$ & $\slot G$ & 1\\
$\slot G D\slot{gA}$ & $\slot G E\slot{gA}$ & $\slot G$ & $\slot g$ & 0\\
$\slot{aG}D\slot g$ & $\slot{aG}E\slot g$ & $\slot g$ & $\slot G$ & 1\\
\hline
\end{tabular}
\end{table}

\emph{Comparison.} Use $\slot{AXa}$ and $\slot{AYa}$, in that
order. Require $R(x,y;1)$ at both single columns. The bit one
here denotes the forbidden order, since the left column is even.
There is no assumption that all six cells of one column precede
those of the other. In particular, exposure is not an input to
any negative calculation.

\emph{Short ends.} For part~(1) use two copies of $\slot{DgA}$,
join at column zero as in the left end test and forbid
$R(x,y;0)$ at $\slot g$. For part~(2) use $\slot{IgA}$ and
$\slot{JgA}$ and require $R(x,y;1)$ at $\slot g$ and at $\slot A$.
For part~(3) use four copies of $\slot{DgA}$. Require the entire
$84$-cell guard word with the copy order specified in the lemma.
Join at column zero on $H_1$ in pairs $(1,3),(2,4)$, directed
forward in rows $A,C$ and backward in $B$.

Each formula above admits a refutation as summarized in
Table~\ref{tab:proofs}. For clarity, a refutation is an ordered
list of additional clauses ending with the empty clause.
For each new clause, provisionally falsify all its literals.
In the specified list of earlier clauses, all but the last
have one remaining literal each as they are visited. Declare
it true and hence its reverse false. The final earlier clause
has every literal false. Induction on the additional clauses
proves that each is a consequence of the initial clauses.
The empty clause proves impossibility. The accompanying
certificates \cite{Files} give the lists of earlier clauses and
the initial subformulas, so that only these unit inferences and
the clause forms above need be checked. The replay totals in
the table include the final empty clauses.
\end{proof}

\begin{table}[ht]
\caption{Refutations. Counts are totals over the cases of each row.
The strip checks repeat Lemma~\ref{gate} on the prefix through $h$.}
\label{tab:proofs}
\centering
\begin{tabular}{lrrrr}
\hline
Calculation & Cases & Initial & Derived & References\\
\hline
Strip checks &2&45&32&84\\
Single guard &1&48&36&108\\
Common pass &3&1081&890&2671\\
End joins &2&475&462&1260\\
Direct propagation &2&617&594&1580\\
Propagation through a test &18&32612&23092&186519\\
Comparison &1&695&577&1816\\
Short ends (1) &1&622&428&1676\\
Short ends (2) &1&291&239&699\\
Short ends (3) &1&383&307&895\\
\hline
Total &32&36869&26657&197308\\
\hline
\end{tabular}
\end{table}

\subsection{Reproduction}
The largest of the 32 local tests uses $186$ cells, two windows of width $31$.
One may reconstruct the full formulas using the rules above.
For $a<b$ the variable number is $1+a+b(b-1)/2$. Its positive literal places $a$ below $b$. We kept only the steps leading to the empty clause
in the LRAT traces \cite{LRAT} from CaDiCaL~2.1.2 \cite{Cadical}.
The program \texttt{reduction/check\_proofs.py} checks the origin
of each retained clause and replays \path{proofs.gz} without
a solver. The same rules are applied by
\texttt{reduction/corner\_proofs.py} to \path{corner-proofs.gz}
for the last three cases. The strip checks use the arrows up to $h$, the comparisons
$0\ord j$ for all other local minima of this prefix, and the
hypothesis that every signal lies below the threshold.

For a positive word, record each vertex position, compare the
ends of each arrow and test each same-page pair for alternation.
To check exposure, compare each designated rank with each open
interval of its page. These checks on the displayed words and the
two column triplings are implemented in \path{reduction/verify.py}.
That program also constructs full folds and checks them starting
from the physical label strings.

As a check on the translation, \path{reduction/fixtures.py}
compares a full stack with the $557$ labels of the positive
width-$112$ example. The negative example has a separate refutation
using only its physical hinges, same-page tests and transitivity.
It uses no guard-word assumptions. This check and eight earlier
negative instances have certificates in \path{physical.gz}.

The extra certificates of Theorem~\ref{promise} admit direct
checks even for long runs. The auxiliary code generates a seed
with $d=3$ and extends the alternating run to the desired length.
In each expanded cell group the copies of $D$ occur consecutively
in forward or reverse order, with the local triples kept together.
Thus the orders can be read one cell at a time. The verifier
\path{reduction/long_replay.cpp} tests all physical incidences
and the overlap inequality using integer arithmetic.

The two examples in Table~\ref{tab:long} use one variable $q$.
The first has only the clause $q\lor q\lor q$. The second also
includes $\neg q\lor\neg q\lor\neg q$. Both
receive all three certificates. In the second case the original
map has no fold by the reduction. Checking the three promised
certificates by itself cannot distinguish the cases.

\begin{table}[ht]
\caption{Full checks of Theorem~\ref{promise} with $k=2$.
Here $B$ is the width outside the overlap. The last column counts
crossings of the first supplied order.}
\label{tab:long}
\centering
\begin{tabular}{lrrrr}
\hline
Formula & $d$ & $n$ & $B$ & Crossings\\
\hline
One clause & 135965 & 24206690 & 4920 & 271986\\
Two clauses & 411267 & 97891440 & 9894 & 822618\\
\hline
\end{tabular}
\end{table}

We also tested the switches with a list of distinct clauses
up to permutation, omitting tautologies. On one variable there
are two such clauses. All four settings on a common map of width
$66\,922$ were checked for their labels, and each of the four
satisfying assignment and setting pairs was lifted and replayed.
On two variables the twelve switches give $4096$ settings.
Direct truth tables give $879$ satisfiable settings and $1024$
satisfying assignment and setting pairs. The script
\texttt{reduction/switches.py} checks the corresponding strip
orders. These experiments are separate from the all-sizes proof.

For Theorem~\ref{prescribe}, \texttt{reduction/projection.py}
enumerates all $14\,060$ noncrossing ten-stamp orders.
Nine respect the prescribed directions and initial minimum
in each setting. The program also tests 896 choices of
assignments and designated variables in the two banks.
For a formula expressing equality of two bits it checks
all four physical words of width $38\,754$ and lifts both
positive settings. The program \texttt{reduction/routing.py}
checks all permutations on two, four and eight wires. It compares
all four assignments of two variables on all $4096$ ordered
formulas of two clauses with their network evaluations.

\subsection{Checking repetitions}
For combined switch and padding examples too large to visit
cell by cell, \path{reduction/repetition.py} uses the following
test. In the three-pass seed of the run $D$, repeat the first
two passes $q$ times, retaining the last pass with its exit.
Copy the label of a longitudinal hinge with its left column.
In each group of the order, repeat these two passes in increasing
or decreasing order of copies, as appropriate. Thus $d=2q+1$.

For $q\ge4$ it suffices to check the four orders and their
agreement at $q=4$ and the width inequality at the desired $q$.
Indeed, each cell of the repeated pair occurs once in the seed,
and the expansion lists each copy once. Deleting any one
two-pass copy and renumbering preserves the relative order of
the retained cells in every list. It preserves all hinges with
both endpoints retained, including their labels and pages, since
the removed width is even. The changed cut and the exceptional
hinge are outside $D$. A wrong direction involves two cells, a
forbidden crossing at most four, and an order disagreement two.
For $q>4$ some copy avoids those cells and can be removed, keeping
the failure. Induction would give a failure at four copies.

For the two opposite unit clauses with two selectors we checked
all four settings by this method. The nine-pass test has width
$70\,888$. At $k=2$ the padded width is $4\,291\,036\,632$ and
the overlap omits $65\,506$ columns. For the separate construction
of Theorem~\ref{ends}, \path{reduction/ends.py} checks the three
orders \eqref{endorders}, both repairs, the restricted comparison
of \eqref{joint}, and physical examples with and without solutions.
The four head orders, all three corner repairs and the physical
certificates of Theorem~\ref{corners} are checked by
\path{reduction/corners.py}. For the two formulas in Table~\ref{tab:long}
the widths are now $7946$ and $12\,654$. In all four combinations of these formulas,
\texttt{reduction/minimal.py} checks \eqref{insertion} and the
induced inner rectangle.
The script \path{reduction/markers.py} checks the construction of
Theorem~\ref{dnnf} on every graph through five vertices.

\subsection{Uniformity and bit complexity}
\begin{proposition}\label{uniform}
Three-literal satisfiability and the explicit three-row problem
reduce to each other in deterministic logarithmic space. From a map, one can obtain a formula whose
satisfying assignments on the stated variables are in bijection
with the folds.
\end{proposition}

\begin{proof}
Use read-only input and write-only output. Check the syntax
of the triples first. We may write a header $1^d0$ followed by
$3\ell$ records of $d+1$ bits each. A record gives a sign
($1$ for positive), then $d$ bits of a name starting at the
least significant bit. Zero padding is allowed. Even $d=0$
is admissible, with the sole name zero. This format and a
delimited list of binary names are interconvertible in logarithmic
space. To pad, first scan for the maximum bit length. The
padded length is at most quadratic in the given length.
On a syntax error return the following negative instance of
width six, verified by a physical refutation in \cite{Files},
\[
  \bits{001010000111101000010000110}.
\]
Reserve both signs per variable.
Index each name by its first occurrence among the $3\ell$ positions.
One may keep the unused indices, taking $t=3\ell$. Compare two
binary names by rescanning their digits, ignoring leading zeros.
A constant number of input positions and counters suffices.
An empty formula gives just the stamp $z$ and a vacuous test.

To output a label, find its endpoints in pass coordinates.
Compute pass lengths by summing slot widths, and locate a
physical column by summing pass lengths. Within a pass account
for reflection and locate the slot in the same way. A slot width
is determined by its type, which can be found by scanning the
literal positions and block indices to test membership in either
side of the test. Thus these calculations are a fixed nesting of
loops. The internal tables, the join rule and the checkerboard
convention give the label. All counters and sums are polynomially
bounded. Recompute them as necessary while printing the labels
in row-major order, taking the edge to the right before the one
below and skipping absent edges.

In the other direction use the proof of
Proposition~\ref{jointformula} with \emph{all} $N^2$ comparisons
as variables, numbering $R_{ij}$ by $Ni+j$ in row-major cell
indices. Repeat the last literal in each short clause to make
three positions. There are $N^2+N^3+M+M^2$ clauses. All their
indices and signs are found by loops over pairs, triples and
hinges, using logarithmic space. On a malformed word output a
variable and its negation as two padded unit clauses. On a valid
word the whole comparison table is uniquely determined by the
order and conversely. The output names are less than $N^2$,
so a common bit width can be computed before emission.
This proves the bijection. In the forward
direction different folds can encode the same assignment.
\end{proof}

\subsection{Bit programs and costs}
Lean~4 verifies the order model of Section~1 for words
with $0$ for mountain and $1$ for valley. The length $5n-3$
determines the width. A dimension header can be checked and
omitted. A word of any other length is rejected, including the
empty word. The verifier requires $3n$ distinct ranks below $3n$.
With both
signs reserved the reduction uses at most $6300(t+\ell+1)^2$
bits, or $6300(4\ell+1)^2$ after renumbering.

The proof relates satisfiability to a feasible strip order and
proves both projection and lifting. It matches the aligned passes
to ordinary grid indices, accounting for every hinge, direction,
page and bit in both descriptions. A proof builder translates
the finite negative certificates into applications of elementary
order lemmas. The kernel checks the resulting terms against the
specified windows. This removes any dependence on the correctness
of the solver or the proof builder.

We also verify polynomial cost bounds for a fixed program printing
the reduced word and a fixed program checking the ranks.
Expressions use constants, loop indices, input queries, arithmetic
on natural numbers, comparisons, conditionals and bounded sums.
The only external queries needed are the input length, one
input bit or one certificate bit. Out-of-range reads give zero.
The intermediate programs use additional queries for signs, name
equality and ranks. We describe their elimination below.

Charge one plus the result at each expression, counting both
branches of a conditional, with an extra unit per iteration of
a sum. To print a word evaluate a length expression, then a digit
expression at each index, charging also for each digit written.
If all query answers and free indices are bounded by $b$, each
fixed expression has cost bounded by a polynomial in $b$.
For example, if the limit of a sum costs at most $P(b)$ and its
body has cost bound $Q$, the index is at most $P(b)$. A bound
for the sum is
\[
  1+P(b)+P(b)\bigl(1+2Q(b+P(b))\bigr).
\]
Lean proves the cost bound by induction on syntax and verifies
one pair of programs for all input lengths. To implement a
bounded existential test, sum its indicator and test positivity.
Count the positions at which the prefix ending there still
consists entirely of ones. For a valid header this count is $d$.
The input length and $d$ give $\ell$ by division. Read signs by
index and compare names one bit at a time using a bounded
universal test. Syntax is checked by bounded tests of the
header and the total length. Substituting these programs for the
intermediate queries gives a single program on all binary words.
For every word $s$ it produces a grid with at most
$6300(4|s|+1)^2$ labels. This grid folds if and only if $s$
encodes a satisfiable formula.

For a map word $w$ with $N$ cells, read a witness as $N$ rows
of $N$ bits and take the row sums as ranks. Check the ranks
including their bounds and distinctness. A rank $i$ can always
be encoded by a row starting with $i$ ones and ending in zeros.
Thus a binary certificate of length at most $(2|w|)^2$ suffices.
These row sums allow arbitrary input bits. They are used only
in the formal bit-access verifier. In ordinary binary notation
the ranks together require $O(n\log(n+1))$ bits.

For the logarithmic workspace bound, let $L$
be the total input length, including any supplied witness.
The cost bounds every value, including partial sums since the
summands are nonnegative. At fixed depth only constantly many
registers and counters are live. They need $O(\log(L+2))$ bits.
One may add by scanning digits, multiply by shifted additions
and use long division, with quotient zero and remainder equal
to the dividend for divisor zero. Each such operation and each
rescan to read a bit takes polynomial time and logarithmic work
space. No counter need hold an entire variable name.

\subsection{A direct machine proof}\label{sec:machine}
The kernel proof of Theorem~\ref{main} can also start from a
computation, bypassing the appeal to the completeness of $\SAT$.
We describe the connection in detail to specify which part of
the complexity statement is verified.

Use a single tape with positions $0,1,\ldots$, the head starting
at zero, and a finite alphabet. A left move at zero stays there.
Initial symbols are fixed functions of the input bit or blank.
One bit per step selects one of two instructions, each specifying
a state, a symbol to write, and a move left, right or stationary.
For $\NP$ we test an accepting state at a polynomial clock
$T=p(|w|)$, existentially choosing the bits. For deterministic
deciders and transducers the two instructions coincide. These
machines must reach by the clock a configuration whose instruction
preserves the state and symbol and stays put. A transducer also
returns the head to zero. A fixed output track gives the entire
word followed by blanks.

These are standard polynomial time conventions
\cite[Chs.~1--2]{AB}. One can test a clock by counting the
input length and keeping a step counter. Conversely, halting
states can be made absorbing up to any polynomial upper bound
with nonnegative integer coefficients. Finite branching takes a
constant number of binary choices per step. A constant number
of tapes can be kept on tracks with marked head positions,
scanning the used interval to read the symbols and update the
tracks at each step. The interval grows by at most a constant
per step, so this costs polynomial time.

\begin{proposition}\label{machines}
In this model, for every polynomially clocked nondeterministic
machine there is a deterministic polynomial-time transducer
printing a well-formed three-row map on every input $w$.
The map folds precisely when the machine accepts $w$.
There is a polynomially clocked nondeterministic machine for
foldability. A deterministic polynomial-time decider for
foldability exists if and only if $\PP=\NP$.
\end{proposition}

\begin{proof}
First use a version of the computation tableau
\cite{AB,Cook}. Take $W=|w|+T+1$ cells. Use a variable
$b_t$ for each choice. Let $H_{tiq}$ indicate head position $i$
and state $q$ at time $t$, and $S_{tia}$ indicate symbol $a$
at $i$. Force the initial head and all $W$ initial symbols by
unit clauses. For $t<T$, $i<W$, and each $q,a$, introduce
a flag $A_{tiqa}$ for the current state and scanned symbol. Impose the
one-way implication
\[
 H_{tiq}\land S_{tia}\ \Longrightarrow\ A_{tiqa}.
\]
For $\epsilon=0,1$, let the corresponding instruction at $(q,a)$
move the head to $i'$, enter $q'$ and write $a'$. Impose
\begin{align*}
 A_{tiqa}\land (b_t=\epsilon)&\ \Longrightarrow\ H_{t+1,i',q'},\\
 A_{tiqa}\land (b_t=\epsilon)&\ \Longrightarrow\ S_{t+1,i,a'},\\
 H_{tiq}\land S_{tja}&\ \Longrightarrow\ S_{t+1,j,a}
   \qquad (j<W,\ j\ne i).
\end{align*}
The last rule copies every symbol off the head and needs no
choice bit. Forbid each $H_{Tiq}$ with $i<W$ and $q$ rejecting.
All clauses have at most three literals.

An accepting computation supplies an assignment by setting the
indicated facts exactly. Conversely, follow the selected bits.
At time $t$ the actual head is at most $t$. Hence it stays in
the window through the final time, even though rules for unreachable
positions may mention a cell just beyond the window. Induction
forces the actual head and all actual symbols in the window at
every time. Extra true flags cannot prevent this implication, so
uniqueness clauses are unnecessary. The terminal prohibition
forces acceptance. This also covers $T=0$ and runs which leave
an accepting state before the clock.

All loops have fixed nesting. Number the four kinds of variables
by distinct residues modulo four, encoding their indices by
repeated use of $(x,y)\mapsto(x+y)^2+x$. This pairing is
injective since the ranges for successive values of $x+y$ are
disjoint. For a bounded concatenation of lists, its length is
the sum of the lengths. Each requested entry lies in the first
sublist for which the cumulative length exceeds its index.
These operations implement the clause queries by the expressions
above. Substitution into the map printer produces the required
label word directly.

For clarity we give the one-tape implementation used in the
formal proof. Store each register in unary on a separate track,
starting at the left endpoint. Fixed expression depth requires
only a fixed number of tracks. A scan of a register of value $r$
to its first zero takes $2r+1$ steps with separate tests and moves.
The machine marks the origin so that it can return there.
Copying, erasing, changing a register by one and reading a bit
at its index take $O(r+1)$ steps. Transfer a register to another
by unit increments or decrements, exhausting the source.
A bounded sum uses registers for the partial sum, remaining
count, index and next term. Each term evaluation restores its
other temporary registers. Products use repeated addition.
For positive $y$, division counts $i<x$ with $(i+1)y\le x$.
The remainder is $x-y\lfloor x/y\rfloor$. Handle zero divisors
as above. Induction on expressions gives polynomial time since
each loop has a polynomial number of iterations with a common
polynomial bound for its body.

The transducer records the output length in unary, computes
each digit in order and appends it to the output track. Reads
of a certificate bit in the printer are replaced by zero before
this track is used. For the verifier, first compute the certificate
bound. A scan writes that many independent bits. Any shorter
certificate can be padded with zeros without changing a query.
The deterministic part then evaluates the rank test, entering
an absorbing state with the resulting decision. The polynomial
clock covers every possible choice sequence.

Finally, run a deterministic decider on the output. A tag
distinguishes printer symbols from symbols already written by the
decider. Read the former through the output track, including its
blanks, and the latter directly. With printing time and output
size bounded by $Q$ and decision time by $P$, this takes at most
$Q+P(Q)+1$ steps. The extra step allows the final cell to acquire
the decider's tag before the configuration becomes stationary.
Thus a polynomial-time decider would put every language in $\NP$
in $\PP$. The converse follows from membership.
\end{proof}

\subsection{Scope of verification}
Lean verifies Proposition~\ref{machines}, including the one-tape
simulations. The theorem \texttt{np\_complete} in \cite{Files} gives
the classification in this model. The theorem
\texttt{polynomial\_iff} gives the equivalence. The comparison
with other machine conventions and the logarithmic workspace
analysis are paper arguments.

The formalization includes Corollaries~\ref{assignment}
and~\ref{larger} at the level of orders, the clause count and
bijection of Proposition~\ref{jointformula}, and the reverse
translation to signed triples in Proposition~\ref{uniform}.
For Theorem~\ref{fixed} it verifies clause selection, the universal
catalogue, invariance of the seams and the exact pairs of cuts
that change. It proves the projection property, equivalence for
serialized words and the bound $6300(t+4(2t)^3+1)^2$ bits.
For Theorem~\ref{prescribe} it verifies the two new orders,
exclusion of the wrong literal in every order, the reduction
for arbitrary designated variables and the lower bound on
changes between locally admissible maps. For
Corollary~\ref{projections} it verifies a single deterministic
polynomial-time transducer and the exact six occurrences
for every input length. It also verifies local admissibility of
all outputs and preservation of the mountain counts in all three
rows. The routing argument and its size analysis are written proofs.
For Theorem~\ref{dnnf} it proves the vertex-cover correspondence
for every graph.

The circuit argument and the general proofs of the certificate
promises are outside the formalization. Lean checks the finite order \eqref{onehinge} and
the endpoint and agreement calculations of Theorem~\ref{ends}.
It checks Lemma~\ref{shortends}, the four head orders with
their terminal properties and the three repairs. For
Theorem~\ref{minimal} it verifies the construction of the inner
order \eqref{insertion} for arbitrary nonempty banks. The
substitution and the two tests for minimality are paper arguments.

The result concerns static states. It gives no bound on the
length of a folding motion and makes no claim about counting all
folds.

\end{document}